\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,adjustbox,graphicx,xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,urlcolor=MidnightBlue,
  pdfauthor={Zibo Diao (Tsinghua University)},pdftitle={The Minimum Geometric Cost of Quantum Code Spaces}]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt}
\allowdisplaybreaks
\newsavebox{\formulabox}
\newcommand{\fitmath}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.885\linewidth
    \resizebox{.885\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\newcommand{\maketitlepage}[2]{%
  \thispagestyle{empty}
  \pdfbookmark[1]{Title and abstract}{cover}
  \begin{center}
  \vspace*{0.36in}
  {\LARGE\bfseries #1\par}
  \vspace{1.1em}
  {\large Zibo Diao\\[4pt]{\normalsize Tsinghua University}\par}
  \vspace{1.25em}
  {\large\bfseries Abstract\par}
  \end{center}
  \noindent #2\par
  \clearpage}
\begin{document}
\pagenumbering{roman}
\maketitlepage{The Minimum Geometric Cost of Quantum Code Spaces}{Nested linear codes over a prime field define a quantum code space spanned by uniform superpositions over cosets. We study its Euclidean spectral cost when the physical symbols occupy prescribed sites in the plane. We prove that an intermediate linear code attains the minimum over all complex superpositions. The minimum is additive under tensor powers, even for arbitrary joint logical amplitudes across copies.

More generally, if orthogonal projection onto the \(n\)-copy space retains a fraction \(p>0\) of a tensor's squared norm, its cost is at least \(n\) times the single-copy minimum minus \(W(S)\log_2(1/p)\), where \(W(S)\) is the normalized Gaussian width of the physical sites. This coefficient is uniformly sharp even for maximum distance separable encodings on strictly convex polygons.

The proof combines a boundary flux estimate for signed tensors, a linear encoding of direction-dependent information sets, and finite-group source polarization. For maximum distance separable encodings, we give a finite formula for the minimum and an example in which neither endpoint code attains it.}
\clearpage
\pagenumbering{arabic}
\setlength{\emergencystretch}{6em}
\tolerance=1500

\section{Introduction}

In Euclidean tensor geometry, a binary equality tensor connecting two sites costs the distance between them. More generally, sharing a common label among several sites has a cost determined by their Gaussian width [1, 2]. These rules provide a geometric measure of multipartite tensors that accounts for both the information carried by their factors and the locations at which that information is available.

For linear codes, this measure admits a particularly useful description. The cost of the indicator tensor of a linear code is an average of logarithmic flattening ranks over geometric cuts [2]. Each rank can be computed by finite-field linear algebra. This makes the geometry of individual linear code tensors accessible.

A quantum code space poses a different problem. Its elements can be arbitrary coherent superpositions of code tensors, with complex amplitudes that need not respect any linear structure. Moreover, when several copies of an encoding are available, their logical inputs can be chosen jointly. The subgroup cut formula does not apply to these general tensors.

We show that a finite optimization over linear codes nevertheless determines the minimum cost of the entire space, for every number of copies. We also prove a quantitative lower bound for tensors that have only partial overlap with the space.

\subsection{Code spaces and geometric cost}

Throughout, \(\log=\log_2\), and \(\ln\) denotes the natural logarithm. We use the convention \(0\log 0=0\). Tensor coefficients are complex, and code dimensions are taken over the indicated finite field.

Let \(m\ge 1\), let \(q\) be prime, and write \(E=\mathbb F_q^m\). For \(z\in E\), set

\[\fitmath{|z\rangle=\bigotimes_{i=1}^m|z_i\rangle.}\]

For any subset \(D\subseteq E\), define its indicator tensor by

\[\fitmath{T_D=\sum_{z\in D}|z\rangle.}\]

We use the same notation for subsets of other finite products of alphabets.

Given linear subspaces \(A\le B\le E\), define the complex code space

\[\fitmath{\mathcal Q(A,B)
=\operatorname{span}_{\mathbb C}
\{T_{z+A}:z\in B\}.}\]

Let \(\Pi_{A,B}\) be its orthogonal projector. The inner product and norm are

\[\fitmath{\langle X,Y\rangle_F=\sum_z\overline{X_z}Y_z,
\qquad
\|X\|_F^2=\langle X,X\rangle_F.}\]

We write \(\|X\|_\infty=\max_z|X_z|\).

Place the \(i\)-th physical symbol at \(x_i\in\mathbb R^2\), and let \(S=\{x_1,\ldots,x_m\}\). All tensor powers are grouped by physical site. In particular,

\[\fitmath{(\mathbb C^E)^{\otimes n}
\simeq\bigotimes_{i=1}^m\mathbb C^{\mathbb F_q^n},}\]

with further grouping when physical locations coincide. Arbitrary joint complex linear operations are allowed on the factors at any one site.

For a nonempty finite set or nonempty compact convex set \(P\subseteq\mathbb R^2\), define

\[\fitmath{W(P)=\sqrt{2\pi}\,
\mathbb E_{G\sim N(0,I_2)}
\max_{x\in P}G\cdot x.}\]

We study the planar geometric cost

\[\fitmath{\Phi(T)=\mathcal P_2(T)=\sup_H H(T),}\]

where \(H\) ranges over the compatible ordinary complex spectral systems on the entire Euclidean plane realizing Euclidean wire distance, in the sense of [1, 2]. We recall the precise spectral properties used in the proof below. In particular, we do not assume that these systems agree on arbitrary tensors.

Define the single-copy linear benchmark

\[\fitmath{a(A,B)=\min_{A\le K\le B}\Phi(T_K),}\]

where \(K\) ranges over \(\mathbb F_q\)-linear subspaces.

\textbf{Theorem 1.} For every prime \(q\), every pair of linear subspaces \(A\le B\le\mathbb F_q^m\), every planar placement, every integer \(n\ge 1\), and every nonzero \(X\in(\mathbb C^E)^{\otimes n}\), let

\[\fitmath{p=\frac{\|\Pi_{A,B}^{\otimes n}X\|_F^2}{\|X\|_F^2}.}\]

If \(p>0\), then

\[\fitmath{\boxed{\Phi(X)+W(S)\log(1/p)\ge n\,a(A,B).}}\tag{1}\]

Consequently,

\[\fitmath{\boxed{
\min_{0\ne X\in\mathcal Q(A,B)^{\otimes n}}\Phi(X)
=n\,a(A,B).
}}\tag{2}\]

A minimizer is \(T_{K_*}^{\otimes n}\), where \(K_*\) is any single-copy minimizer in the definition of \(a(A,B)\).

Thus neither arbitrary coherent amplitudes nor joint logical inputs across copies can improve on the best single-copy linear construction. The projection bound gives more information: when \(W(S)>0\), a cost deficit of \(s\) below the exact-space minimum forces the squared projection fraction to be at most \(2^{-s/W(S)}\).

For exact code-space membership, we prove a stronger statement in Theorem 8. Every ordinary spectral system \(H\) on the entire plane satisfies the lower bound \(H(X)\ge n\,a(A,B)\) separately. This second argument does not use the modular boundary flux estimate needed for (1).

\subsection{Consequences for MDS encodings}

Consider integers \(t\ge 2\) and odd \(\ell\ge 3\), set \(m=2t+\ell\), and let \(q\ge m+\ell\) be prime. Suppose

\[\fitmath{C\le\mathbb F_q^\ell\times\mathbb F_q^m}\]

is a linear \([m+\ell,t+\ell]\) maximum distance separable (MDS) code. The first \(\ell\) symbols are logical inputs at a common contraction point, and the remaining \(m\) symbols are physical outputs at the vertices of a strictly convex polygon.

The physical projection of \(C\) is a linear code \(B\). Its subcode \(A\) obtained by setting the logical symbols to zero has dimension \(t\). Each physical word in \(B\) uniquely determines its logical word, giving a surjection

\[\fitmath{\lambda_0:B\longrightarrow\mathbb F_q^\ell}\]

with kernel \(A\). For a logical linear subspace \(M\le\mathbb F_q^\ell\), write \(D_M=\lambda_0^{-1}(M)\).

The normalized encoding is an isometry \(V\) with image \(\mathcal Q(A,B)\). The relevant single-copy benchmark is therefore

\[\fitmath{h_*=\min_{M\le\mathbb F_q^\ell}\Phi(T_{D_M}).}\]

Theorem 1 gives the projection inequality

\[\fitmath{\mathcal P_2(X)+W(S)\log(1/p_n)\ge nh_*,}\]

where \(p_n\) is the squared projection fraction onto \(\operatorname{im}V^{\otimes n}\). Here \(W(S)\) is half the polygon's perimeter.

We derive a finite formula for \(h_*\) involving only distances between polygon vertices and dimensions of intersections of logical subspaces. In particular, the formula contains neither spectral optimization nor continuous integration. The optimization over logical subspaces is essential: we give an explicit \([10,5]\) MDS code over \(\mathbb F_{13}\) and a strictly convex seven-vertex placement for which both \(T_A\) and \(T_B\) are strictly more expensive than an intermediate linear code tensor.

We also show that no constant \(c<1\) can replace the coefficient \(W(S)\) in (1) by \(cW(S)\) uniformly over these MDS placements.

\subsection{Proof ideas and relation to previous work}

The subgroup formula of [2] immediately suggests optimizing over intermediate linear codes. A flag argument shows that even intermediate linear codes coupling several copies cannot beat the single-copy benchmark. The difficulty is to remove both linearity and the equal-amplitude restriction.

A direct comparison with individual coset tensors would encounter

\[\fitmath{|B/A|^n=q^{n(\dim B-\dim A)}}\]

orthogonal possibilities. In the MDS setting, this number is \(q^{n\ell}\). Selecting a single logical word can therefore introduce a loss proportional to the number of logical symbols. Our proof avoids this loss by constructing a comparison tensor adapted to the entire logical amplitude distribution.

There are three main ingredients.

First, we establish a boundary estimate for signed tensors whose supports share prescribed information sets with a common linear reference code. Wang [3] and Zhan [4] use lattice boxes with dual-code checks in their analyses of linear MDS tensors and quantum erasure-code routing. Bergamo [5] uses an orthogonal decomposition in the analysis of contracted code tensors. We combine these ideas in a form that permits arbitrary common information sets in the chambers of a finite directional arrangement. In particular, the designated inputs need not be the symbols with the highest projections.

Second, we use the maximum and minimum sharing constructions of Bergamo [5] to encode the prescribed directional choices. The encoding has two properties: every joint input has a common preparation upper bound, and the encoded target attains that bound as a directional flux. This yields a correlation inequality in which the coefficient of the logarithmic correlation loss is independent of the number of tensor factors.

Third, we use source polarization. The binary recursion is related to Ar{\i}kan's source polarization [6] and the multilevel polarization of Sahebi and Pradhan [7]. We prove the conditional coset statement we need directly. Its important feature is that each transformed row has a fixed reference subspace, independent of the realized prefix, although its affine translate may depend arbitrarily on that prefix.

For a fixed original copy count \(n\), we introduce an auxiliary amplification length \(b=2^k\). Polarization produces a signed target with squared correlation at least \(2^{-o(b)}\) with the transformed code-space tensor. The target has a row-by-row affine description, enabling us to use the reference codes from the flag argument.

To handle a general tensor \(X\), we first approximate its normalized projection by an average of local unitary images of \(X^{\otimes b}\). We perform this averaging at the original physical sites, before introducing any auxiliary encoding sites. This order is what gives the coefficient \(W(S)\) in (1). The more expensive auxiliary geometry subsequently multiplies only an \(o(b)\) loss.

\subsection{Scope of the results}

The proof uses the ordinary spectral geometry of [1, 2], the subgroup cut formula of [2], and the uniform wire-testing, two-dimensional modular flat, and boundary flux results of [2]. We state the required inputs explicitly. We do not extend the subgroup cut formula to arbitrary tensors.

The prime-field assumption ensures that the additive subgroups obtained by polarization are linear subspaces over the original field. The proof does not establish the corresponding \(\mathbb F_q\)-linear benchmark for general prime powers.

The MDS and polygon hypotheses are unnecessary for Theorem 1. They identify the particular encoding space and simplify its finite cost formula. The finite formula is an exact characterization, not a claim of polynomial-time optimization in the number of logical symbols.

\section{Spectral preliminaries}

\subsection{Ordinary spectral systems}

We recall the properties of ordinary complex spectral systems from [1, 2] that will be used throughout.

For every finite point set \(P\) of positive diameter, an ordinary system on the plane has the form

\[\fitmath{H(T)=W(P)\log\varphi_P(T),}\]

where \(\varphi_P\) is multiplicative under tensor products, additive under direct sums taken in blocks at every site, and monotone under sitewise linear restrictions. Inserting or deleting trivial factors preserves \(H\). We do not require the functions \(\varphi_P\) for different point sets to agree under these operations.

A nonzero tensor at one site has cost zero, and \(H(0)=-\infty\). Nonzero scalar multiplication and local invertible transformations preserve cost. A common \(d\)-valued label at all sites of \(P\) costs \(W(P)\log d\). In particular, a binary wire between two sites costs their Euclidean distance.

Every nonzero tensor has nonnegative finite cost. A lower bound of zero follows by extracting a nonzero coefficient. A finite upper bound follows by preparing all indices at one site and distributing them along a star.

For tensors \(Z_1,\ldots,Z_L\) of the same format, with \(S\) containing all their nontrivial sites, the ordinary sum satisfies

\[\fitmath{H\left(\sum_{j=1}^L Z_j\right)
\le\max_j H(Z_j)+W(S)\log L.}\tag{3}\]

Indeed, first form a block direct sum at each site, and then map the blocks to their common output spaces. The direct-sum and restriction rules give (3). No orthogonality assumption is needed.

In an arbitrary ordinary spectral space, the same argument replaces \(W(S)\) by the cost of a common binary label on the image sites. This cost is at most the length of any connecting tree, since binary wires and local equality constraints along the tree generate the label. For a one-point image the label costs zero. We call the additional term in (3) the selector cost.

Taking the supremum preserves the upper bound (3). For products, we use only

\[\fitmath{\begin{aligned}
\Phi(U\otimes V)&\le\Phi(U)+\Phi(V),\\
\Phi(U^{\otimes b})&=b\Phi(U).
\end{aligned}}\tag{4}\]

The second equality follows by taking the power within each fixed system \(H\) before taking the supremum. We will not assume equality in the first inequality.

\subsection{Directional integration and subgroup tensors}

Let \(\sigma\) be the measure on the unit circle satisfying

\[\fitmath{\int_{\mathbb S^1} f(g)\,d\sigma(g)
=\sqrt{2\pi}\,\mathbb E_{G\sim N(0,I_2)}f(G)}\]

for positively homogeneous integrable functions of degree one. In angular coordinates \(d\sigma=d\theta/2\), so \(\sigma(\mathbb S^1)=\pi\). Directional integrals without an indicated domain are taken over \(\mathbb S^1\).

For a finite set or compact convex set \(P\), write

\[\fitmath{h_P(g)=\max_{x\in P}g\cdot x.}\]

Then \(W(P)=\int h_P(g)\,d\sigma(g)\).

For a set \(I\) of coordinate labels, let \(\pi_I\) denote coordinate projection, and let \(r_T(I)\) denote the complex matrix rank of the flattening of \(T\) across \(I\mid I^c\). The trivial cuts of a nonzero tensor have rank one.

We use the subgroup cut and greedy projection formulas of [2, Appendix A]. Suppose \(K\) is a subgroup of a finite product of finite abelian groups, with its coordinates at \(x_j\). Set

\[\fitmath{I_x(g,s)=\{j:g\cdot x_j>s\}.}\]

For every ordinary system on the entire plane,

\[\fitmath{\begin{aligned}
r_{T_K}(I)
&=\frac{|\pi_I K|\,|\pi_{I^c}K|}{|K|},\\
H(T_K)
&=\frac12\int\int_{\mathbb R}
\log r_{T_K}(I_x(g,s))\,ds\,d\sigma(g).
\end{aligned}}\tag{5}\]

Equivalently, order the coordinates by decreasing \(g\cdot x_j\), using a fixed order to break ties. Let \(J_j(g)\) be the coordinates preceding \(j\). Then

\[\fitmath{\begin{aligned}
H(T_K)=\int\sum_j
\bigl(&\log|\pi_{J_j(g)\cup\{j\}}K|\\
&-\log|\pi_{J_j(g)}K|\bigr)
\,g\cdot x_j\,d\sigma(g).
\end{aligned}}\tag{6}\]

The contributions of a tied group sum to a quantity independent of its internal order. Both formulas apply also to affine cosets. They hold for every \(H\) in the definition of \(\Phi\), and hence compute \(\Phi(T_K)\).

For a linear code over \(\mathbb F_q\) with scalar coordinates, the increments in (6) are either zero or \(w=\log q\). The coordinates with nonzero increments constitute an information set: their coordinate functionals form a basis of the dual code space.

\subsection{Uniform bounds, probes, and boundary flux}

We specify the external inputs from [2] used in the proof of the projection bound.

A uniform bound \(M\) for a tensor with a specified finite set of sites means that its price is at most \(M\) under every nonexpanding map of those sites into every complete ordinary complex spectral space. Such a bound gives an upper bound \(\lambda M\) for a \(\lambda\)-Lipschitz image, for every \(\lambda>0\).

The network contraction rule of [2] allows uniform bounds for factors to be added when bounding a contraction. In testing the output, one may first pass to a price-preserving complete geodesic spectral extension and extend the nonexpanding map to the internal sites. Moving an index of dimension \(d\) through distance \(r\) costs at most \(r\log d\).

The wire-testing result of [2], ``Testing an upper bound by wires,'' has the following consequence. For a nonzero tensor \(Z\) on a finite planar set and every \(\delta>0\), one may choose a finite test set \(U\) containing the tensor sites and an auxiliary center, together with a product \(P\) of binary wires on \(U\), of total Euclidean length \(w_P\), such that

\[\fitmath{H_\iota(Z)+H_\iota(P)
\le \Phi(Z)+\delta+w_P}\tag{7}\]

for every nonexpanding image \(\iota\) of \(U\). Here \(H_\iota\) denotes the price in the tested image space.

For finitely many tensors, we may use a common test set and a common product of probes by taking the union of the test sets and combining the probes with multiplicity. Each additional wire costs at most its original length in a nonexpanding image.

Finally, we use the two-dimensional modular flat theorem and the absolute-small-error form of the boundary flux lemma of [2]. The required boundary statement is as follows.

Fix a nonempty finite terminal set \(S_0\) and a finite arrangement of lines through the origin in direction space. At scale \(N\to\infty\), suppose the tensor legs are at \(y_j\in S_0\), with positive integer dimensions \(d_j\) satisfying

\[\fitmath{\sum_j\log d_j=O(N).}\]

Let \(B_N\ne 0\) have coefficients in \(\{0,1,-1\}\). In each open chamber, designate a set \(I_g\) of input legs, constant within the chamber, such that projection of the support of \(B_N\) onto these inputs is a bijection onto all input words.

If \(B_N'\) has a nonnegative uniform upper bound \(M_N\) and satisfies

\[\fitmath{\|B_N'-B_N\|_\infty\le 2^{-\omega(N)},}\]

then

\[\fitmath{M_N\ge
\int\sum_{j\in I_g}(\log d_j)\,g\cdot y_j\,d\sigma(g)
-o(N).}\tag{8}\]

The legs, their dimensions, and their designated inputs may depend on \(N\). The terminal set and the directional arrangement must remain fixed.

The applications below verify these conditions explicitly. In particular, uniform scaling bounds will be used in place of any assumption that a fixed ordinary system is homogeneous under dilation for arbitrary tensors.

\section{Linear codes across several copies}

We first show that allowing linear dependencies across copies does not improve the benchmark.

\textbf{Lemma 2.} For every linear subspace \(K\) satisfying \(A^n\le K\le B^n\),

\[\fitmath{\Phi(T_K)\ge n\,a(A,B).}\tag{9}\]

\textbf{Proof.} Write a word of \(E^n\) as \((z_1,\ldots,z_n)\). Define

\[\fitmath{K_j=\{u\in E:
(0^{j-1},u,v)\in K
\text{ for some }v\in E^{n-j}\}.}\]

These are the successive images of the filtration of \(K\) by vanishing initial coordinates. Rank-nullity at each step gives

\[\fitmath{A\le K_j\le B,
\qquad
\dim K=\sum_{j=1}^n\dim K_j.}\]

For \(I\subseteq[m]\), let \(\pi_I\) act on the coordinates in \(I\) in every copy. We claim that

\[\fitmath{\dim\pi_I K\ge\sum_{j=1}^n\dim\pi_I K_j.}\]

For each \(j\), choose a basis of \(\pi_I K_j\) and lift it to vectors of \(K\) whose first \(j-1\) copies vanish. After projection onto \(I\), these vectors are linearly independent: in any nontrivial linear relation, the earliest copy with a nonzero coefficient would give a nontrivial relation among the chosen basis vectors in that copy.

Applying the same argument to \(I^c\) and using (5), we obtain

\[\fitmath{\begin{aligned}
\log r_{T_K}(I)
&=w\bigl(\dim\pi_I K+\dim\pi_{I^c}K-\dim K\bigr)\\
&\ge\sum_{j=1}^n\log r_{T_{K_j}}(I).
\end{aligned}}\]

Every geometric cut selects the same physical coordinates in all copies. If sites coincide, the inequality still holds for labeled coordinates, while geometric cuts never separate labels at the same site.

Integrating by (5) now gives

\[\fitmath{\Phi(T_K)\ge\sum_{j=1}^n\Phi(T_{K_j})
\ge n\,a(A,B).}\]

This proves the lemma.

\section{A boundary estimate for signed tensors}

The next step is to compare general tensors with targets that need not be indicators of linear codes. The structure we will use is the ability to read the target from prescribed coordinate sets.

\subsection{Common information sets}

Let \(J\) be a finite nonempty set of scalar ports with alphabet \(\mathbb F_q\), at positions \(z_j\in\mathbb R^2\). Multiple ports may have the same position.

A finite arrangement of lines through the origin partitions direction space into open chambers. We call a nonzero direction general if it lies on none of the lines. For each chamber \(\Gamma\), choose a subset \(I_\Gamma\subseteq J\), and put \(I_g=I_\Gamma\) for \(g\in\Gamma\). Write \(\mathcal I\) for this family.

Consider a signed tensor

\[\fitmath{Y=\sum_{c\in\mathcal D}\epsilon_c|c\rangle,
\qquad
\epsilon_c\in\{-1,1\},
\qquad
\mathcal D\subseteq\mathbb F_q^J.}\]

Suppose there is one linear reference code \(K\le\mathbb F_q^J\) such that, for every general direction, both maps

\[\fitmath{\begin{aligned}
\pi_{I_g}:\mathcal D&\longrightarrow\mathbb F_q^{I_g},\\
\pi_{I_g}:K&\longrightarrow\mathbb F_q^{I_g}
\end{aligned}}\tag{10}\]

are bijections. In particular, all the sets \(I_g\) have the same size \(r=\dim K\), and \(\|Y\|_F^2=q^r\).

Define the designated information-set flux

\[\fitmath{F_{\mathcal I}(z)
=w\int\sum_{j\in I_g}g\cdot z_j\,d\sigma(g).}\]

This quantity depends on the chosen information sets. We do not assume that it equals the spectral cost of \(Y\).

Let \(S_z=\{z_j:j\in J\}\), and put

\[\fitmath{D_z=\sum_{z\in S_z}\|z\|.}\]

The sum is over distinct positions. A star centered at the origin gives this upper bound on the binary selector cost when the center is included in the test set.

Write

\[\fitmath{\mathsf h_2(u)=-u\log u-(1-u)\log(1-u)}\]

for binary Shannon entropy.

\textbf{Lemma 3.} Under hypothesis (10), suppose

\[\fitmath{Y=Z_1+Z_0,
\qquad
\langle Z_1,Z_0\rangle_F=0,
\qquad
\alpha=\frac{\|Z_1\|_F^2}{\|Y\|_F^2}.}\]

Then

\[\fitmath{\boxed{
\begin{aligned}
F_{\mathcal I}(z)\le{}&
\alpha\Phi(Z_1)+(1-\alpha)\Phi(Z_0)\\
&+D_z\mathsf h_2(\alpha).
\end{aligned}
}}\tag{11}\]

A price term with zero weight is omitted.

\textbf{Proof.} We first assume \(0<\alpha<1\). Fix \(\delta>0\). Apply (7) to \(Z_1\) and \(Z_0\), taking the auxiliary center to be the origin. Combine their test sets and probes to obtain a finite set \(U\supseteq S_z\cup\{0\}\) and a common product \(P\) of binary wires, of total length \(w_P\), such that

\[\fitmath{H_\iota(Z_i)+H_\iota(P)
\le\Phi(Z_i)+\delta+w_P,
\qquad i\in\{0,1\},}\]

for every nonexpanding image of \(U\). We retain test points even if they do not carry a port.

We construct a large tensor network whose ideal boundary has the desired information-set flux. We will approximate this boundary by retaining a small collection of types in an orthogonal expansion of the network.

\subsection{Dual-code checks on a lattice box}

Regard \(Y\) as one component and each wire in \(P\) as a separate component. Index the components by \(\nu\).

For component \(\nu\), let \(J_\nu\) be its port set, \(m_\nu=|J_\nu|\), \(a_\nu\) its alphabet size, \(K_\nu\) its reference code, and \(d_\nu=\dim K_\nu\). Write \(I_{\nu,g}\) for its designated inputs.

For the main component, these data are \(J,q,K,r,I_g\). For each binary wire, use the repetition code of length two and dimension one, taking the higher-projection endpoint as input. Refine the directional arrangement to include all probe projection comparisons. Trivial probes at coincident sites can be removed.

The port sets of the components are disjoint. Let \(s=\sum_\nu m_\nu\). Give every individual port \(j\) its own lattice basis vector \(e_j\), and define

\[\fitmath{\pi:\mathbb R^s\longrightarrow\mathbb R^2,
\qquad
\pi(e_j)=z_j,}\]

where probe ports use their actual endpoints. The lattice coordinates are distinct even when physical positions coincide.

For an integer \(R\ge 1\), let

\[\fitmath{\mathcal O_R=\{0,\ldots,R-1\}^s.}\]

At every \(o\in\mathcal O_R\), place a block \(Y\otimes P\), with port \(j\) at \(\pi(o+e_j)/R\).

For component \(\nu\), place a dual-code check tensor \(T_{K_\nu^\perp}\) at every lattice point

\[\fitmath{y\in\bigcup_{j\in J_\nu}(\mathcal O_R+e_j).}\]

All its ports are at the single physical point \(\pi(y)/R\). Connect its port \(j\) to the corresponding port of the block at \(y-e_j\) when that block exists. Otherwise leave the check port external.

The dual is with respect to the standard bilinear dot product over \(\mathbb F_{a_\nu}\). Checks at the same physical position remain separate tensors, and only the specified ports are contracted. Each check tensor costs zero because all its ports are at one point.

\subsection{Simultaneous readability in every chamber}

Fix a general direction. Orient each block component with inputs \(I_{\nu,g}\) and outputs \(J_\nu\setminus I_{\nu,g}\). Orient its checks with the complementary input and output sets.

The check orientation is valid because

\[\fitmath{\pi_{J_\nu\setminus I_{\nu,g}}:
K_\nu^\perp\longrightarrow
\mathbb F_{a_\nu}^{J_\nu\setminus I_{\nu,g}}}\]

is a bijection. Indeed, a dual codeword vanishing outside \(I_{\nu,g}\) pairs with \(K_\nu\) using only the coordinates in \(I_{\nu,g}\). The latter projection is surjective, so the dual word must vanish. The domain and codomain have equal dimension.

For a lattice point \(y\), define

\[\fitmath{\mu_g(y)=
\sum_\nu\sum_{j\in J_\nu\setminus I_{\nu,g}}y_j.}\]

Along an oriented edge from a block to a check, the lattice point changes from \(o\) to \(o+e_j\), increasing \(\mu_g\) by one. Along an oriented edge from a check to a block, it changes from \(y\) to \(y-e_j\) for \(j\in I_{\nu,g}\), leaving \(\mu_g\) unchanged.

Processing nodes in increasing order of \(\mu_g\), with checks before blocks at equal values, is therefore an acyclic evaluation order. The external inputs are precisely the unconnected check ports in the complementary input sets.

This argument imposes no ordering of the physical projections of block inputs relative to block outputs.

Place an arbitrary signed permutation matrix on each internal edge. Its underlying permutation is a bijection in either orientation. For each chamber, every assignment of the external inputs extends uniquely to all internal indices and external outputs.

Consequently, the ideal boundary tensor \(\mathcal B\) has coefficients in \(\{0,1,-1\}\), and its support projects bijectively onto the designated external inputs in every chamber. The signed permutations are fixed independently of the direction, so all chambers describe one and the same boundary tensor.

\subsection{Boundary size and flux}

Take \(\tau\) parallel boxes with separate ports, where

\[\fitmath{\tau=R^3,
\qquad
N=\tau R^{s-1},
\qquad
V_R=\tau R^s=RN.}\]

Here \(N\) is the boundary scale and \(V_R\) is the total number of main blocks.

Let \(M_\nu\) be the number of checks for component \(\nu\) in one box. The union of its translated boxes satisfies

\[\fitmath{M_\nu-R^s=O(R^{s-1}).}\]

To see this, fix one translated box. Each other translate can add lattice points only in a boundary layer of constant thickness.

For each port of component \(\nu\), there are \(M_\nu-R^s\) external copies per box. Thus the total external bit count \(B_R\) and input bit count \(A_R\) are

\[\fitmath{\begin{aligned}
B_R&=\tau\sum_\nu m_\nu(M_\nu-R^s)\log a_\nu,\\
A_R&=\tau\sum_\nu(m_\nu-d_\nu)(M_\nu-R^s)\log a_\nu.
\end{aligned}}\]

Both are \(O(N)\), and \(A_R\) is independent of the chamber.

To compute the external input flux, first count all check inputs and then subtract those supplied by existing blocks. Each check has a fixed number of inputs at a common position. Its full contribution is linear in \(g\), so its integral vanishes.

For a block at \(o\), the subtracted contribution of component \(\nu\) is

\[\fitmath{\begin{aligned}
&-\frac{\log a_\nu}{R}
\sum_{j\in J_\nu\setminus I_{\nu,g}}
(\pi(o)+z_j)\cdot g\\
&=\frac{\log a_\nu}{R}
\left(
\sum_{j\in I_{\nu,g}}z_j-\sum_{j\in J_\nu}z_j
-(m_\nu-d_\nu)\pi(o)
\right)\cdot g.
\end{aligned}}\]

The last two terms in parentheses are independent of the directional choice and integrate to zero after taking the dot product with \(g\).

The remaining term integrates to \(F_{\mathcal I}(z)/R\) for the main component and to the wire length divided by \(R\) for each probe. The total boundary flux, before discretizing its positions, is therefore exactly

\[\fitmath{N\bigl(F_{\mathcal I}(z)+w_P\bigr).}\tag{12}\]

\subsection{Orthogonality and absolute approximation error}

Expand every main block as \(Z_1+Z_0\), leaving the probes and checks unchanged. For \(\omega\in\{0,1\}^{V_R}\), let \(\mathcal B_\omega\) be the boundary tensor of the corresponding choice of summands.

Independently choose a uniform signed permutation on each internal edge, using the same choices in the ideal network and all its expansion terms. For an edge of alphabet size \(a\), write its matrix as

\[\fitmath{U_{ij}=\xi_j\mathbf 1_{\{i=\varpi(j)\}},}\]

where \(\varpi\) is a uniform permutation and the \(\xi_j\) are independent uniform real signs, independent of \(\varpi\). Then

\[\fitmath{\mathbb E\,U_{ij}\overline{U_{i'j'}}
=\frac1a\mathbf 1_{\{i=i'\}}\mathbf 1_{\{j=j'\}}.}\]

The signs eliminate cross terms with different column indices, and the permutation makes the remaining row index uniform.

Applying this identity on each internal edge of the Frobenius inner product of two expansion terms gives

\[\fitmath{\begin{aligned}
\mathbb E\langle\mathcal B_\omega,\mathcal B_{\omega'}\rangle_F
=2^{A_R}\prod_{v=1}^{V_R}
\frac{\langle Z_{\omega_v},Z_{\omega'_v}\rangle_F}
{\|Y\|_F^2}.
\end{aligned}}\tag{13}\]

For the normalization, each edge pairs the two copies separately at its two half-edges and contributes \(a_\nu^{-1}\). The remaining sum factors into local inner products. The ideal squared norms for a block component and a check are \(a_\nu^{d_\nu}\) and \(a_\nu^{m_\nu-d_\nu}\), respectively. Their combined ideal factor is

\[\fitmath{\begin{aligned}
\prod_\nu
a_\nu^{d_\nu V_R+(m_\nu-d_\nu)\tau M_\nu-m_\nu V_R}
=2^{A_R}.
\end{aligned}}\]

Replacing each main-block ideal squared norm by the appropriate inner product gives (13).

For example, a single box with no probes, a binary repetition code of length two, and \(R=2\) has four blocks. The two translated boxes have six points in their union, giving six checks and eight internal edges. There are four external ports, of which two are inputs. The ideal normalization is \(2^{4+6-8}=2^2\), as required.

Since \(Z_1\perp Z_0\), the expectation in (13) vanishes whenever \(\omega\ne\omega'\).

Fix \(0<\eta<\min(\alpha,1-\alpha)\). Discard the expansion terms with

\[\fitmath{\left|\frac{|\omega|}{V_R}-\alpha\right|>\eta,}\]

where \(|\omega|\) is the Hamming weight. Let \(\mathcal E\) be their sum.

By (13) and orthogonality,

\[\fitmath{\begin{aligned}
\mathbb E\|\mathcal E\|_F^2
&=2^{A_R}
\Pr\left(
\left|\frac{\operatorname{Bin}(V_R,\alpha)}{V_R}
-\alpha\right|>\eta
\right)\\
&\le 2^{A_R+1}e^{-c_{\alpha,\eta}V_R}
\end{aligned}}\]

for some \(c_{\alpha,\eta}>0\). For the last inequality, the logarithmic moment generating function of a centered Bernoulli variable has value and derivative zero at the origin. Choosing sufficiently small positive and negative exponential parameters bounds the two tails exponentially in \(V_R\).

Because \(A_R=O(N)\) and \(V_R=RN\), there is a fixed choice of the edge matrices for which

\[\fitmath{\begin{aligned}
\|\mathcal E\|_\infty
&\le\|\mathcal E\|_F\\
&\le 2^{(A_R+1)/2}e^{-c_{\alpha,\eta}V_R/2}\\
&=2^{-\omega(N)}.
\end{aligned}}\tag{14}\]

This choice works simultaneously for all expansion terms and all chambers. The calculation uses second-moment orthogonality, not independence of the expansion terms.

\subsection{Uniform cost of the retained terms}

At every lattice center \(o\), fix the number \(k_o\) of parallel blocks assigned \(Z_1\), and let \(\alpha_o=k_o/\tau\).

Once these counts are fixed, the choices of positions of the \(Z_1\) blocks form a Cartesian product over the centers. By multilinearity, we may sum the choices separately at each center before contracting the checks.

To test a nonexpanding image of the network, include the internal sites and the scaled test sets

\[\fitmath{\frac{\pi(o)+U}{R}}\]

for every center. These sets include the star centers \(\pi(o)/R\).

At a given center, write \(C_\xi\) for the main-block product corresponding to a position choice \(\xi\), and \(P_o\) for the common product of the parallel probes. The fixed signed permutations can be left in the contraction or absorbed as local invertible transformations. They do not depend on \(\xi\).

If \(\delta_o\) is the common binary label price on the main-port image sites, the sum and product rules within the same tested system give

\[\fitmath{\begin{aligned}
H_\iota\left(\left(\sum_\xi C_\xi\right)\otimes P_o\right)
\le{}&\max_\xi H_\iota(C_\xi\otimes P_o)\\
&+\delta_o\log\binom{\tau}{k_o}.
\end{aligned}}\]

In particular, there is no selector cost at the probe sites. The star on the main-port image sites has length at most \(D_z/R\), giving

\[\fitmath{\delta_o\log\binom{\tau}{k_o}
\le\frac{\tau D_z}{R}\mathsf h_2(\alpha_o).}\]

The binomial coefficient bound follows by considering the corresponding term of the binomial expansion with parameter \(k_o/\tau\), with the endpoints interpreted directly.

The scaled test set maps into the tested space by a \(1/R\)-Lipschitz map. Applying the uniform scaling rule to (7), the total cost at this center is at most

\[\fitmath{\frac{\tau}{R}
\left[
\alpha_o\Phi(Z_1)+(1-\alpha_o)\Phi(Z_0)
+w_P+\delta+D_z\mathsf h_2(\alpha_o)
\right].}\]

This argument does not use homogeneity of any fixed ordinary spectral system.

Define

\[\fitmath{\bar\alpha=R^{-s}\sum_o\alpha_o.}\]

Summing the uniform bounds over centers and using concavity of binary entropy, we obtain the following uniform bound for each fixed count table:

\[\fitmath{\begin{aligned}
N\bigl[
&\bar\alpha\Phi(Z_1)+(1-\bar\alpha)\Phi(Z_0)\\
&+w_P+\delta+D_z\mathsf h_2(\bar\alpha)
\bigr].
\end{aligned}}\tag{15}\]

Every retained table satisfies \(|\bar\alpha-\alpha|\le\eta\).

Two further steps are needed to apply the boundary flux estimate.

First, the boundary positions lie in a fixed bounded region. For a fixed \(\rho>0\), move them to a fixed finite grid within distance \(\rho\). The extra uniform transportation cost is at most \(\rho B_R\), while the flux changes by at most \(\pi\rho B_R\). Both quantities are \(O(\rho N)\).

Keep the original directional arrangement and input assignments. At a common grid point, group only legs that have identical input status in every chamber. The number of groups is bounded in terms of the grid and arrangement; absent groups may be represented by one-dimensional factors. Moving and grouping preserve the support bijections, total bit count, and coefficientwise approximation error.

Second, the number of count tables is at most

\[\fitmath{(\tau+1)^{R^s}.}\]

On the fixed grid, the selector cost of summing the retained tables is at most

\[\fitmath{O_\rho(R^s\log(\tau+1))=o(N).}\]

The implied constant may depend on the previously fixed probes, ports, and grid, but not on \(R\).

The maximum of (15) over retained tables, plus the transportation and final selector costs, is therefore a nonnegative uniform bound on the retained sum. The ideal boundary is nonzero and has signed coefficients and the required support bijections. By (14), the retained sum is nonzero for sufficiently large \(R\) and satisfies the absolute error condition in (8).

Comparing (12) and (15) by (8), first let \(R\to\infty\) and then \(\rho\downarrow0\). The probe length \(w_P\) cancels, leaving

\[\fitmath{\begin{aligned}
F_{\mathcal I}(z)\le
\max_{|\theta-\alpha|\le\eta}
\bigl[
&\theta\Phi(Z_1)+(1-\theta)\Phi(Z_0)\\
&+D_z\mathsf h_2(\theta)
\bigr]+\delta.
\end{aligned}}\]

Letting \(\eta,\delta\downarrow0\) proves (11).

If \(\alpha=0\) or \(1\), use only the nonzero summand, with no probabilistic expansion or position selector. The rest of the argument is unchanged. Empty and full information sets are also allowed; their flux is zero.

\subsection{Correlation under a preparation upper bound}

The following consequence of Lemma 3 will be used after encoding the prescribed information sets.

\textbf{Corollary 4.} Suppose \(Y\) satisfies (10), and write \(F_0=F_{\mathcal I}(z)\). Let \(Z\ne 0\) have squared normalized correlation

\[\fitmath{f=\frac{|\langle Y,Z\rangle_F|^2}
{\|Y\|_F^2\|Z\|_F^2}>0.}\]

Assume that for every integer \(k\ge 1\) and every \(\lambda\in\mathbb C\),

\[\fitmath{\Phi(Y^{\otimes k}-\lambda Z^{\otimes k})\le kF_0}\tag{16}\]

whenever the difference is nonzero. Then

\[\fitmath{\boxed{\Phi(Z)+D_z\log(1/f)\ge F_0.}}\tag{17}\]

\textbf{Proof.} Orthogonally decompose \(Y^{\otimes k}\) into its projection \(C_k\) onto the line spanned by \(Z^{\otimes k}\) and its remainder \(L_k\). The relative squared norm of the projection is \(p_k=f^k\).

The tensor \(Y^{\otimes k}\) has the product information sets, reference code \(K^k\), and flux \(kF_0\). Its set of distinct physical sites is unchanged.

For \(0<f<1\), Lemma 3 and (16) give

\[\fitmath{kF_0
\le p_k k\Phi(Z)+(1-p_k)kF_0+D_z\mathsf h_2(p_k).}\]

It follows that

\[\fitmath{\begin{aligned}
F_0-\Phi(Z)
&\le \frac{D_z\mathsf h_2(p_k)}{kp_k}\\
&\le D_z\left(\log(1/f)+\frac{\log e}{k}\right).
\end{aligned}}\]

The last inequality uses \(-(1-u)\ln(1-u)\le u\) and \(\log(1/p_k)=k\log(1/f)\). Letting \(k\to\infty\) proves the result.

If \(f=1\), the tensors are proportional, and the single-summand case of Lemma 3 suffices.

The preparation hypothesis (16) is substantive. For example, take \(Y=Z\) to be the \(q\)-ary repetition tensor at two distinct sites, and designate its first port as the input in every chamber. Condition (10) holds, but \(F_0=0\) and \(\Phi(Y)>0\). Thus (16) already fails for \(k=1\) and \(\lambda=0\).

The next construction produces an encoding for which the required preparation bound does hold.

\section{Encoding prescribed directional information sets}

We now derive a comparison theorem for an arbitrary complex tensor \(X\). The cost of its correlation loss will depend on the directional arrangement but not on the number of ports.

\textbf{Theorem 5.} Suppose the signed tensor \(Y\) and a linear reference code \(K\) satisfy (10). Let the port positions \(x_j\) belong to a fixed nonempty finite set \(S\subseteq\mathbb R^2\).

Suppose the directional arrangement consists of \(d\ge 1\) lines through the origin with unit normals \(n_1,\ldots,n_d\). If there are no dividing lines, one may add a line without changing the input sets.

Define

\[\fitmath{R_0=\max_{x\in S}\|x\|,
\qquad
\delta(g)=\min_{1\le a\le d}|g\cdot n_a|,}\]

and, for \(L>0\), let

\[\fitmath{\rho_L=R_0\,\sigma\{g:\delta(g)\le R_0/L\}.}\]

Then \(\rho_L\to 0\) as \(L\to\infty\).

For every nonzero complex tensor \(X\) of the same format with

\[\fitmath{f=\frac{|\langle Y,X\rangle_F|^2}
{\|Y\|_F^2\|X\|_F^2}>0,}\]

and every \(L>0\),

\[\fitmath{\boxed{
\begin{aligned}
\Phi(X)\ge{}&
w\int\sum_{j\in I_g}g\cdot x_j\,d\sigma(g)\\
&-w|J|\rho_L-2dL\log(1/f).
\end{aligned}
}}\tag{18}\]

In particular, for fixed arrangement and \(L\), the coefficient \(2dL\) of the correlation loss is independent of \(|J|\).

\textbf{Proof.} We construct an encoding whose leaf locations belong to a set of at most \(2d\) points. Prescribed input membership will be represented by the sign of a directional height.

\subsection{Directional heights}

For each chamber \(\Gamma\), there are signs \(\varepsilon_{\Gamma,a}\in\{-1,1\}\) such that

\[\fitmath{\Gamma=\{g:\varepsilon_{\Gamma,a}g\cdot n_a>0
\text{ for all }a\}.}\]

Set

\[\fitmath{h_\Gamma(g)=L\min_{1\le a\le d}
\varepsilon_{\Gamma,a}g\cdot n_a.}\]

For each port \(j\), define

\[\fitmath{h_j(g)=\max_{\Gamma:\,j\in I_\Gamma}h_\Gamma(g).}\]

If the maximum ranges over an empty set, use \(h_j(g)=-L|g\cdot n_1|\).

Each function is a finite maximum-minimum formula in linear forms whose coefficient vectors belong to

\[\fitmath{\mathcal L_L=\{\pm Ln_a:1\le a\le d\}.}\]

For a general direction, the oriented forms of its own chamber are all positive. Every other chamber differs in at least one sign. Consequently,

\[\fitmath{h_j(g)>0\ \Longleftrightarrow\ j\in I_g,
\qquad
|h_j(g)|\ge L\delta(g).}\tag{19}\]

\subsection{Linear sharing and root recovery}

Represent each maximum-minimum formula by a binary tree, using distinct leaf registers for repeated occurrences of a subformula.

Encode a root letter \(c\in\mathbb F_q\) by the following two rules. At a maximum node, copy the parent letter to both children. At a minimum node, sum over all pairs \(a,b\in\mathbb F_q\) satisfying \(a+b=c\). At a leaf, output its letter at the point giving the corresponding linear form.

Let \(U_j\) be the resulting complex linear map for port \(j\), and put

\[\fitmath{U=\bigotimes_{j\in J}U_j.}\]

If the tree for \(j\) has \(s_j\) splitting nodes, a given root letter has exactly \(q^{s_j}\) leaf words. The full leaf word recovers all internal letters and the root, since a copy node recovers its parent from a child and a split node recovers its parent by addition. Thus the leaf sets of distinct roots are disjoint, and

\[\fitmath{U_j^\dagger U_j=q^{s_j}I,
\qquad
U^\dagger U=q^{\sum_j s_j}I.}\]

In particular, \(U\) preserves squared normalized correlation.

Let \(E_j(c)\) be the leaf word set for root \(c\), and let

\[\fitmath{E_j^{\mathrm{all}}=\bigcup_{c\in\mathbb F_q}E_j(c).}\]

The copy and split constraints are homogeneous linear equations. Since all internal letters are recoverable from the leaves, \(E_j(0)\) and \(E_j^{\mathrm{all}}\) are linear spaces of dimensions \(s_j\) and \(s_j+1\), respectively. Each \(E_j(c)\) is an affine coset of \(E_j(0)\).

For a subset \(F\) of the leaves, its observation either determines the root or has the same set of possible values for every root. Indeed, the sets \(\pi_F E_j(c)\) are cosets of \(\pi_F E_j(0)\), and the induced linear map from the one-dimensional root space to their quotient is either injective or zero.

At a copy node, the parent becomes determined when either child is determined. If neither is determined, both observations can be realized for every parent letter. At a split node, both children must be determined to recover the parent. If one is undetermined, choose a feasible value of the other and choose the undetermined child to accommodate any specified parent value.

Expose the leaves in decreasing order of their projection onto \(g\). The first height at which the root is determined is therefore the maximum of the child heights at a copy node and their minimum at a split node. Induction from the leaves gives exactly \(h_j(g)\). Ties can be resolved in any fixed order without changing the height.

\subsection{The cost of the encoding map}

For \(E_j(0)\), let \(b_j(g)\) be the sum of the projection-dimension increments in the preceding greedy order, each multiplied by its leaf projection. Write

\[\fitmath{\beta_j=\int b_j(g)\,d\sigma(g).}\]

View \(U_j\) as the tensor

\[\fitmath{\sum_c |c\rangle\otimes U_j|c\rangle}\]

with its root leg placed at \(z\). This is a linear subgroup tensor describing the relation between the root and its leaves.

For any prefix in the combined projection order of the root and leaves, let \(F\) be its set of leaves. Its projection dimension is \(\dim\pi_F E_j(0)\) plus one precisely when the root has been exposed or the observed leaves determine the root. The additional dimension appears once, at height \(\max(h_j(g),g\cdot z)\).

The greedy formula (6) therefore gives, for every ordinary system,

\[\fitmath{H(U_j;z)=
w\left[
\beta_j+\int\max(h_j(g),g\cdot z)\,d\sigma(g)
\right].}\tag{20}\]

This calculation concerns the linear encoding tensor, not the arbitrary input \(X\).

Define

\[\fitmath{B_0=w\sum_{j\in J}
\left[\beta_j+\int(h_j(g))_+\,d\sigma(g)\right]}\]

and

\[\fitmath{C_x=w\sum_{j\in J}
\left[\beta_j+
\int\max(h_j(g),g\cdot x_j)\,d\sigma(g)\right],}\]

where \(u_+=\max(u,0)\).

Contracting the encoding roots locally with \(X\) at their original sites gives

\[\fitmath{\Phi(UX)\le\Phi(X)+C_x.}\]

Alternatively, place all roots at the origin. Every joint input at that site costs zero. Thus, for every integer \(k\ge 1\) and every nonzero joint input \(R\) of the appropriate format, (20) gives

\[\fitmath{\begin{aligned}
\Phi(UX)&\le\Phi(X)+C_x,\\
\Phi(U^{\otimes k}R)&\le kB_0.
\end{aligned}}\tag{21}\]

The second inequality applies to arbitrary joint inputs, not just product inputs.

\subsection{Common information sets after encoding}

Refine the directional arrangement by the comparison lines \(g\cdot(y-y')=0\) for distinct leaf locations \(y,y'\in\mathcal L_L\). Fix an order for leaves at the same location. All greedy choices are then constant in each refined chamber.

This refinement is only used to verify the common information-set property. The original values of \(d\) and \(\rho_L\) in the theorem remain unchanged.

For each general direction, make the following choice of input leaves in tree \(j\).

If \(j\in I_g\), take the greedy information set of \(E_j^{\mathrm{all}}\). Its \(s_j+1\) letters determine the root and all leaves. If \(j\notin I_g\), take the greedy information set of \(E_j(0)\). Its \(s_j\) letters project bijectively onto all input words in \(E_j(0)\), and hence also in every affine coset \(E_j(c)\).

The first group of trees determines the roots in \(I_g\). By (10), these roots determine all the remaining roots. The second group of trees can then be recovered using their root letters and the designated inputs. Every assignment of the designated leaves is feasible and has a unique completion.

The same argument applies to the encoded reference code

\[\fitmath{\left\{(v_j)_{j\in J}:
\begin{array}{l}
\text{there exists }c\in K\text{ such that}\\
v_j\in E_j(c_j)\text{ for every }j
\end{array}
\right\}.}\]

This is a linear space, being the projection of the joint linear constraints on roots and leaves. One such space works in all refined chambers.

The coefficients of \(UY\) remain in \(\{0,1,-1\}\), since each complete leaf word determines a unique root word.

In tree \(j\), the sum of the projections of the selected input leaves is

\[\fitmath{b_j(g)+\mathbf 1_{\{j\in I_g\}}h_j(g)
=b_j(g)+(h_j(g))_+.}\]

Indeed, allowing the root to vary adds precisely the single dimension appearing at its recovery height. The encoded information-set flux is therefore \(B_0\).

We may now apply Corollary 4 to \(UY\) and \(UX\). Its preparation hypothesis follows from (21), because

\[\fitmath{\begin{aligned}
&(UY)^{\otimes k}-\lambda(UX)^{\otimes k}\\
&\qquad=U^{\otimes k}
\bigl(Y^{\otimes k}-\lambda X^{\otimes k}\bigr).
\end{aligned}}\]

The output sites lie in \(\mathcal L_L\), so their star has length at most \(2dL\). Correlation is preserved by \(U\). Consequently,

\[\fitmath{\Phi(UX)+2dL\log(1/f)\ge B_0.}\tag{22}\]

\subsection{Recovering the original flux}

Combining (21) and (22) gives

\[\fitmath{\Phi(X)+2dL\log(1/f)\ge B_0-C_x.}\]

Write \(u_j=g\cdot x_j\). When \(\delta(g)>R_0/L\), equation (19) implies

\[\fitmath{(h_j)_+-\max(h_j,u_j)
=-\mathbf 1_{\{j\notin I_g\}}u_j.}\]

For a general direction, the difference between the left and right sides is \(-(u_j-h_j)_+\) when \(h_j>0\), and \(-(h_j-u_j)_+\) when \(h_j<0\). In either case its magnitude is at most \(|u_j|\le R_0\).

Thus the exceptional directions contribute an error of at most \(\rho_L\) per port. Since \(\int u_j\,d\sigma=0\),

\[\fitmath{\int-\mathbf 1_{\{j\notin I_g\}}u_j\,d\sigma
=\int\mathbf 1_{\{j\in I_g\}}u_j\,d\sigma.}\]

It follows that

\[\fitmath{B_0-C_x\ge
w\int\sum_{j\in I_g}g\cdot x_j\,d\sigma(g)
-w|J|\rho_L.}\]

The union of the finitely many dividing lines has measure zero on the circle, so \(\rho_L\to0\). This proves (18).

The distinction between ports and locations is essential here. The number of ports can grow without changing the set \(\mathcal L_L\) of possible encoding endpoints.

\section{Conditional coset polarization}

We next construct targets with high correlation with arbitrary logical amplitudes. All entropies in this section are classical Shannon entropies, denoted by \(\mathsf H\). They will be used to construct comparison tensors, not as spectral cost formulas.

The binary recursion follows the source-polarization framework of [6], with the possibility of multiple subgroup levels as in [7]. We give a self-contained proof of the conditional version needed here.

\textbf{Lemma 6.} Let \(G\) be a fixed finite-dimensional \(\mathbb F_q\)-vector space, where \(q\) is prime. Let \(U\) be a random variable with an arbitrary distribution on \(G\).

For every \(b=2^k\), there exists an invertible matrix \(R_b\in\operatorname{GL}_b(\mathbb F_q)\), which can be chosen independently of the distribution of \(U\).

For independent copies \(U_1,\ldots,U_b\), put

\[\fitmath{(U'_1,\ldots,U'_b)=R_b(U_1,\ldots,U_b).}\]

There are linear subspaces \(M_1,\ldots,M_b\le G\), chosen from the source distribution, transform, and row index but independently of the realized prefix values, such that, with

\[\fitmath{h_i=\mathsf H(U'_i\mid U'_{<i}),
\qquad
e_i=\mathsf H(U'_i+M_i\mid U'_{<i}),}\]

we have

\[\fitmath{\boxed{
\sum_{i=1}^b
\left(\bigl|h_i-\log|M_i|\bigr|+e_i\right)=o(b).
}}\tag{23}\]

Here \(U'_i+M_i\) is the coset-valued random variable in \(G/M_i\). The limit is along \(b=2^k\to\infty\), with \(G\) and the source distribution fixed.

\textbf{Proof.} We first analyze one polarization step for a random variable \(U\) with finite side information \(Y\).

Let \(P=\mathcal L(U\mid Y)\) be the random conditional distribution, and let \(Q\) be an independent copy of \(P\). For two independent copies of \((U,Y)\), use the invertible transform

\[\fitmath{(U_1,U_2)\longmapsto(U_1+U_2,U_2).}\]

The two child problems are

\[\fitmath{(U_1+U_2;Y_1,Y_2)}\]

and

\[\fitmath{(U_2;Y_1,Y_2,U_1+U_2).}\]

If the original conditional entropy is \(h\), their conditional entropies are \(h+\Delta\) and \(h-\Delta\), where

\[\fitmath{\Delta=\mathbb E[\mathsf H(P*Q)-\mathsf H(P)]\ge0.}\]

The nonnegativity follows because convolution is a mixture of translates and entropy is concave. The sum of the child entropies is \(2h\) by invertibility and the chain rule.

\subsection{Small entropy gain implies a fixed subgroup}

We prove that small \(\Delta\) forces the conditional distributions to be close, on average, to uniform distributions on cosets of a single subgroup. The subgroup will not depend on the observed side information.

For \(a\in G\), write \((\tau_aP)(x)=P(x-a)\), and define

\[\fitmath{d_a=\mathbb E\|\tau_aP-P\|_{\mathrm{TV}},
\qquad
r_a=\mathbb E\sum_{x\in G}P(x)P(x+a),}\]

where \(\|P-Q\|_{\mathrm{TV}}=\frac12\sum_x|P(x)-Q(x)|\).

The function

\[\fitmath{x\longmapsto -x\log x+\frac{x^2}{2\ln2}}\]

is concave on \([0,1]\). Applying its concavity coordinatewise to \(P*Q=\sum_a Q(a)\tau_aP\) gives

\[\fitmath{\begin{aligned}
\mathsf H(P*Q)-\mathsf H(P)
\ge\frac1{4\ln2}
\sum_{a,c}Q(a)Q(c)\|\tau_aP-\tau_cP\|_2^2.
\end{aligned}}\]

Taking expectations, using independence of \(P,Q\), and grouping by \(u=a-c\), we obtain

\[\fitmath{\Delta\ge\frac1{4\ln2}
\sum_{u\in G}r_u\,\mathbb E\|\tau_uP-P\|_2^2.}\]

The inequality \(\|v\|_1^2\le|G|\|v\|_2^2\) and Jensen's inequality imply

\[\fitmath{\mathbb E\|\tau_uP-P\|_2^2\ge\frac{4d_u^2}{|G|}.}\]

Hence

\[\fitmath{\sum_{a\in G}r_a d_a^2\le |G|(\ln2)\Delta.}\tag{24}\]

For \(\kappa>0\), let

\[\fitmath{M=\langle a:d_a\le\kappa\rangle}\]

be the generated additive subgroup. Since \(q\) is prime, \(M\) is an \(\mathbb F_q\)-linear subspace.

Translation invariance of total variation and the triangle inequality give

\[\fitmath{d_{a+c}\le d_a+d_c,
\qquad d_{-a}=d_a.}\]

Every element of \(M\) is reached from zero by a shortest path in the finite generating graph with at most \(|G|-1\) edges. Therefore

\[\fitmath{d_a\le(|G|-1)\kappa
\qquad(a\in M).}\]

On the other hand, (24) yields

\[\fitmath{\sum_{a\notin M}r_a
\le\frac{|G|(\ln2)\Delta}{\kappa^2}.}\]

Define

\[\fitmath{\overline P=\frac1{|M|}\sum_{a\in M}\tau_aP.}\]

The distribution \(\overline P\) is uniform within each \(M\)-coset and preserves the mass that \(P\) assigns to each coset. Moreover,

\[\fitmath{\mathbb E\|P-\overline P\|_{\mathrm{TV}}
\le(|G|-1)\kappa.}\]

For each side-information value, let \(C_Y\) be a coset of maximum conditional mass. If the coset masses of \(P\) are \(p_C\), then

\[\fitmath{\begin{aligned}
\|\overline P-\operatorname{Unif}(C_Y)\|_{\mathrm{TV}}
&=1-\max_Cp_C\\
&\le1-\sum_Cp_C^2.
\end{aligned}}\]

The expectation of the last expression is the probability that two conditionally independent letters differ by an element outside \(M\), namely \(\sum_{a\notin M}r_a\). Thus

\[\fitmath{\begin{aligned}
\mathbb E\|P-\operatorname{Unif}(C_Y)\|_{\mathrm{TV}}
\le (|G|-1)\kappa+
\frac{|G|(\ln2)\Delta}{\kappa^2}.
\end{aligned}}\tag{25}\]

For \(\Delta>0\), take \(\kappa=\Delta^{1/3}\). When \(\Delta=0\), use the subgroup generated by the elements with \(d_a=0\). Then \(d_a=0\) throughout \(M\), and (24) gives \(r_a=0\) outside \(M\). Both error terms vanish.

For an explicit continuity bound, define

\[\fitmath{\eta(u)=\min\{1,(|G|-1+|G|\ln2)u^{1/3}\}.}\]

Let \(\xi_G(v)\) be the maximum absolute entropy difference between distributions on at most \(|G|\) letters at total variation distance at most \(v\). Compactness of the finite probability simplex implies \(\xi_G(v)\to0\) as \(v\downarrow0\).

By (25), the expected total variation distance is at most \(\eta(\Delta)\). Passing to the quotient by \(M\) does not increase total variation, and it sends \(\operatorname{Unif}(C_Y)\) to a point mass.

Applying Markov's inequality with threshold \(\sqrt{\eta(\Delta)}\) when \(\eta(\Delta)>0\), we conclude that

\[\fitmath{\bigl|h-\log|M|\bigr|+
\mathsf H(U+M\mid Y)
\le\omega_G(\Delta),}\tag{26}\]

where one may take

\[\fitmath{\omega_G(u)=
2\xi_G(\sqrt{\eta(u)})
+2\sqrt{\eta(u)}\log|G|.}\]

The function is bounded, vanishes at zero, and is continuous there. Crucially, \(M\) was defined from quantities already averaged over the side information.

\subsection{Recursion and the linear transform}

Choose a uniform random path through the binary recursion tree. Let \(H_k,\Delta_k\) denote the conditional entropy and entropy gain of the problem reached at depth \(k\). At the next step the entropy is equally likely to be \(H_k+\Delta_k\) or \(H_k-\Delta_k\). Therefore

\[\fitmath{\mathbb E H_{k+1}^2-\mathbb E H_k^2
=\mathbb E\Delta_k^2.}\]

Since \(0\le H_k\le\log|G|\),

\[\fitmath{\sum_{k\ge0}\mathbb E\Delta_k^2\le(\log|G|)^2.}\]

It follows that \(\Delta_k\to0\) in probability. Boundedness and continuity at zero of \(\omega_G\) imply

\[\fitmath{\mathbb E\omega_G(\Delta_k)\longrightarrow0.}\]

By (26), the average error over the leaves at depth \(k\) tends to zero.

It remains to verify that the recursion gives the claimed invertible transform with the specified output order. Start with \(R_1=I\). On \(2b\) inputs, form pairwise sums and second letters. Recursively apply \(R_b\) to the sequence of sums and to the sequence of second letters, outputting the entire transformed first sequence before the transformed second sequence.

The upper sequence consists of \(b\) independent copies of the first child problem, including any original side information. When processing the lower sequence, knowing all upper outputs is equivalent, by invertibility of \(R_b\), to knowing the individual pairwise sums. Together with the original side information, these are exactly the side information for \(b\) independent copies of the second child problem.

Induction therefore identifies the leaf conditional laws with the conditional laws in the actual output order. The transform is invertible and independent of the source distribution. Using the trivial initial side information and summing (26) over all leaves gives (23).

Only weak polarization is needed: the proof requires a vanishing average entropy error, not a specified rate of convergence of decoding probabilities.

\section{Signed targets for arbitrary logical amplitudes}

Fix the original copy count \(n\), and let

\[\fitmath{G=B^n/A^n,
\qquad
\lambda:B^n\longrightarrow G}\]

be the quotient map.

Let \(T\) be an arbitrary unit tensor in \(\mathcal Q(A,B)^{\otimes n}\). The coset indicator tensors are orthogonal and have squared norm \(|A|^n\). Consequently, there is a unique unit complex amplitude vector \((\psi_u)_{u\in G}\) such that

\[\fitmath{T=|A|^{-n/2}
\sum_{z\in B^n}\psi_{\lambda(z)}|z\rangle.}\tag{27}\]

No product assumption is imposed on these logical amplitudes.

Let \(U\) have distribution \(\Pr(U=u)=|\psi_u|^2\), and apply Lemma 6 to obtain \(R_b,M_i,h_i,e_i\).

At every physical site, apply the same matrix \(R_b\) to the corresponding letters of the \(b\) blocks. This is a sitewise basis permutation, denoted by \(\mathcal L_b\). Set

\[\fitmath{T_b=\mathcal L_b(T^{\otimes b}).}\]

On physical rows, the transformation is

\[\fitmath{z'_i=\sum_{j=1}^b(R_b)_{ij}z_j.}\]

It preserves \((B^n)^b\) and \((A^n)^b\), and satisfies

\[\fitmath{\lambda(z'_i)=\sum_{j=1}^b(R_b)_{ij}\lambda(z_j).}\]

Thus the logical variables under the squared coefficient distribution of \(T_b\) have exactly the joint distribution of \((U'_1,\ldots,U'_b)\). The transformation permutes physical basis words and never adds amplitudes of different words.

Define the row reference codes

\[\fitmath{K_i=\lambda^{-1}(M_i).}\tag{28}\]

They satisfy

\[\fitmath{A^n\le K_i\le B^n,
\qquad
\dim K_i=n\dim A+\dim M_i.}\]

\subsection{Affine choices depending on the prefix}

For every row \(i\) and every logical prefix \(v\in G^{i-1}\), choose a coset \(C_{i,v}\in G/M_i\). Define

\[\fitmath{\begin{aligned}
\mathcal D_b=\{(z_1,\ldots,z_b)\in(B^n)^b:\ 
&\lambda(z_i)\in C_{i,\lambda(z_{<i})}\\
&\text{for every }i\}.
\end{aligned}}\tag{29}\]

Here \(\lambda(z_{<i})\) denotes the sequence of preceding logical labels.

For every feasible prefix of physical rows, the allowed next row is an affine coset of \(K_i\). Its size is \(|K_i|=|A|^n|M_i|\), independently of the prefix. Hence

\[\fitmath{|\mathcal D_b|=\prod_{i=1}^b|K_i|.}\]

The affine offsets may depend nonlinearly on the preceding rows, and \(\mathcal D_b\) need not be linear.

\textbf{Lemma 7.} The cosets in (29) can be chosen so that there is a signed tensor

\[\fitmath{Y_b=\sum_{z\in\mathcal D_b}\epsilon_z|z\rangle,
\qquad \epsilon_z\in\{-1,1\},}\]

with

\[\fitmath{\frac{|\langle Y_b,T_b\rangle_F|^2}
{\|Y_b\|_F^2\|T_b\|_F^2}
\ge2^{-o(b)}.}\tag{30}\]

Moreover, for every choice of scalar information sets \(I_i\) of \(K_i\), the disjoint union \(\bigsqcup_i I_i\) is a common information set of \(\mathcal D_b\) and the linear reference code

\[\fitmath{K^{(b)}=K_1\oplus\cdots\oplus K_b.}\]

The direct sum here is on separate coordinate rows.

\textbf{Proof.} Independently choose the coset for each positive-probability prefix \(v\) according to

\[\fitmath{\mathcal L(U'_i+M_i\mid U'_{<i}=v).}\]

Choose cosets arbitrarily at zero-probability prefixes.

Write

\[\fitmath{P_z=|(T_b)_z|^2,
\qquad
r_z=\Pr(z\in\mathcal D_b).}\]

For \(P_z>0\), every prefix along \(z\) has positive probability, as does the actual next coset. By independence of the chosen table entries,

\[\fitmath{\begin{aligned}
r_z=\prod_i\Pr\bigl(
&U'_i+M_i=\lambda(z_i)+M_i\\
&\mid U'_{<i}=\lambda(z_{<i})\bigr)>0.
\end{aligned}}\]

Taking logarithms and averaging gives

\[\fitmath{\sum_{z:P_z>0}P_z\log r_z=-\sum_i e_i.}\tag{31}\]

In (27), conditioned on its logical label, a physical word is uniform within its coset. The basis permutation preserves entropy, so

\[\fitmath{\mathsf H(P)=b\bigl(n\log|A|+\mathsf H(U)\bigr).}\]

Invertibility and the chain rule also give

\[\fitmath{\sum_i h_i=b\mathsf H(U).}\]

Consider the absolute amplitude captured by the random support. Jensen's inequality yields

\[\fitmath{\begin{aligned}
\mathbb E_{\mathcal D_b}
\sum_{z\in\mathcal D_b}|(T_b)_z|
&=\sum_{P_z>0}\sqrt{P_z}\,r_z\\
&=\sum_{P_z>0}P_z\,
2^{\log r_z-\frac12\log P_z}\\
&\ge2^{\frac12\mathsf H(P)-\sum_i e_i}.
\end{aligned}}\]

The support size satisfies

\[\fitmath{\log|\mathcal D_b|=bn\log|A|+\sum_i\log|M_i|.}\]

It follows that a fixed choice of cosets satisfies

\[\fitmath{\begin{aligned}
\frac{\sum_{z\in\mathcal D_b}|(T_b)_z|}
{\sqrt{|\mathcal D_b|}}
&\ge
2^{\frac12\sum_i(h_i-\log|M_i|)-\sum_i e_i}\\
&\ge 2^{-o(b)},
\end{aligned}}\]

where the second inequality is (23).

Real signs suffice even for complex amplitudes. For any finite family of complex numbers \((a_z)\),

\[\fitmath{\max_{\epsilon_z\in\{-1,1\}}
\left|\sum_z\epsilon_z a_z\right|
\ge\frac2\pi\sum_z|a_z|.}\]

To prove this, average \(\sum_z|\operatorname{Re}(e^{i\theta}a_z)|\) over \(\theta\). Its average is \(2\sum_z|a_z|/\pi\). Choose an angle attaining at least this average and select the signs of the corresponding real parts.

Applying the inequality to the chosen support gives (30). More explicitly, let

\[\fitmath{s_b=\log(\pi/2)+
\sum_{i=1}^b
\left(e_i+\frac12\bigl|h_i-\log|M_i|\bigr|\right).}\]

Then \(s_b\ge0\), \(s_b=o(b)\), and

\[\fitmath{\frac{|\langle Y_b,T_b\rangle_F|}
{\|Y_b\|_F\|T_b\|_F}\ge2^{-s_b}.}\]

Finally, choose any information set \(I_i\) of \(K_i\) in every row. Given all the designated letters, the first row is uniquely determined because its coset is fixed and projects bijectively onto its information set. This determines the second row's coset, and hence its entire word. Continuing inductively recovers every row.

Every assignment of the designated letters is feasible, since each affine coset projects surjectively onto its underlying code's information set. The projection is therefore a bijection. The direct sum \(K^{(b)}\) has the same rowwise information set.

The lemma asserts commonality for all such rowwise choices, not equality of the complete information-set families of \(\mathcal D_b\) and \(K^{(b)}\).

The logarithmic loss in squared correlation is at most \(2s_b=o(b)\). In contrast, counting all logical words at amplification length \(b\) would incur a potential loss of \(bn(\dim B-\dim A)\log q\) bits.

\subsection{Geometric flux of the target}

Fix \(n,A,B\), the placement, and the unit code-space tensor \(T\). Use the directional arrangement consisting of all distinct lines

\[\fitmath{g\cdot(x_i-x_j)=0}\]

for nonzero position differences. If all positions coincide, every nonzero tensor costs zero, \(W(S)=0\), and Theorem 1 holds directly. Otherwise, the number \(d\ge1\) of distinct lines is fixed independently of \(b\) and the row codes.

In row \(i\), order all \(mn\) scalar ports of \(K_i\) by decreasing physical projection, resolving coincident-site ties in a fixed order. Select a port exactly when its addition increases the projection dimension by one. The selected coordinate functionals form a basis of \(K_i^*\), so the resulting \(I_{i,g}\) is an information set.

Let

\[\fitmath{I_g^{(b)}=\bigsqcup_{i=1}^b I_{i,g}.}\]

By Lemma 7, this is a common information set of \(\mathcal D_b\) and \(K^{(b)}\). By (6) and Lemma 2, its flux satisfies

\[\fitmath{\begin{aligned}
F_b
&=w\int\sum_{j\in I_g^{(b)}}g\cdot x_j\,d\sigma(g)\\
&=\sum_{i=1}^b\Phi(T_{K_i})\\
&\ge bn\,a(A,B).
\end{aligned}}\tag{32}\]

Here \(x_j\) denotes the physical location of the corresponding scalar port. The equality computes the costs of the linear reference codes. No subgroup formula has been applied to the generally nonlinear signed target \(Y_b\).

\section{Projection onto the entire code space}

We now prove the main theorem. The averaging step below is applied to the full orthogonal projector, rather than to any one coset or code tensor.

\textbf{Proof of Theorem 1.} For \(a\in A^n\), define the basis translation

\[\fitmath{\mathcal X_a|z\rangle=|z+a\rangle.}\]

For \(v\in(B^n)^\perp\), define the phase operator

\[\fitmath{\mathcal Z_v|z\rangle
=\exp\left(\frac{2\pi i}{q}v\cdot z\right)|z\rangle.}\]

The dot product is the standard finite-field dot product on \(E^n\), with its value represented modulo \(q\) in the exponential. Both operators factor into unitaries at the physical sites.

Take \(a\) and \(v\) independently and uniformly from their respective spaces. Averaging over \(v\) eliminates all words outside \(B^n\) by character orthogonality and the identity \(((B^n)^\perp)^\perp=B^n\). Averaging next over \(a\) gives

\[\fitmath{\mathbb E_{a,v}\mathcal X_a\mathcal Z_v|z\rangle
=\mathbf 1_{\{z\in B^n\}}
\frac1{|A|^n}\sum_{a\in A^n}|z+a\rangle.}\]

This is the orthogonal projection onto the span of the normalized coset indicators. Consequently,

\[\fitmath{\boxed{
\mathbb E_{a,v}\mathcal X_a\mathcal Z_v
=\Pi_{A,B}^{\otimes n}.
}}\tag{33}\]

\subsection{Approximating the projection at the original sites}

Let \(X\ne0\) have projection fraction \(p>0\), and put

\[\fitmath{\Pi=\Pi_{A,B}^{\otimes n},
\qquad
X_0=\frac{X}{\|\Pi X\|_F},
\qquad
T=\Pi X_0.}\]

Then

\[\fitmath{\|T\|_F=1,
\qquad
\|X_0\|_F^2=p^{-1}.}\]

Fix \(\varepsilon>0\). Independently apply the random operation in (33) to each of \(b\) blocks of \(X_0^{\otimes b}\). A resulting sample has expectation \(T^{\otimes b}\) and squared norm \(p^{-b}\).

Take

\[\fitmath{L_b=\left\lceil 2^{2\varepsilon b}p^{-b}\right\rceil}\]

independent samples and let \(Z_b\) be their arithmetic average. The Hilbert-space variance identity gives

\[\fitmath{\mathbb E\|Z_b-T^{\otimes b}\|_F^2
=\frac{p^{-b}-1}{L_b}
\le2^{-2\varepsilon b}.}\]

Thus there is a deterministic average satisfying

\[\fitmath{\|Z_b-T^{\otimes b}\|_F\le2^{-\varepsilon b}.}\]

It is nonzero because the target has norm one.

Each sample differs from \(X^{\otimes b}\) by a local invertible transformation and a nonzero scalar. Applying (3) and (4) on the original site set \(S\), we obtain

\[\fitmath{\begin{aligned}
\Phi(Z_b)
&\le b\Phi(X)+W(S)\log L_b\\
&\le b\Phi(X)+W(S)
\bigl[b\log(1/p)+2\varepsilon b+1\bigr].
\end{aligned}}\tag{34}\]

This is the only step that pays the full exponential cost associated with \(p^{-b}\). In particular, its selector coefficient is the width of the original physical sites.

\subsection{Correlation after polarization}

Let \(b=2^k\), and use the polarization construction for the unit tensor \(T\). Write

\[\fitmath{T_b=\mathcal L_b(T^{\otimes b}),
\qquad
\widetilde Z_b=\mathcal L_b Z_b.}\]

Since \(\mathcal L_b\) is a sitewise unitary basis permutation,

\[\fitmath{\Phi(\widetilde Z_b)=\Phi(Z_b),
\qquad
\|\widetilde Z_b-T_b\|_F\le2^{-\varepsilon b}.}\]

Choose \(Y_b\) as in Lemma 7. With \(s_b=o(b)\) from its proof,

\[\fitmath{\frac{|\langle Y_b,T_b\rangle_F|}{\|Y_b\|_F}
\ge2^{-s_b}.}\]

The triangle inequality and Cauchy-Schwarz give, for sufficiently large \(b\),

\[\fitmath{\begin{aligned}
\sqrt{f_b}
&=\frac{|\langle Y_b,\widetilde Z_b\rangle_F|}
{\|Y_b\|_F\|\widetilde Z_b\|_F}\\
&\ge\frac{2^{-s_b}-2^{-\varepsilon b}}
{1+2^{-\varepsilon b}}\\
&\ge2^{-s_b-2}>0.
\end{aligned}}\]

The last step uses \(\varepsilon b\ge s_b+1\) eventually. Thus

\[\fitmath{0\le\log(1/f_b)\le2s_b+4=o(b).}\tag{35}\]

This is why the weak polarization estimate of Lemma 6 suffices.

\subsection{Comparing the two bounds}

Fix \(L>0\). Apply Theorem 5 to \(Y_b\) and \(\widetilde Z_b\), using the common information sets \(I_g^{(b)}\) and reference code \(K^{(b)}\). The number of scalar ports is \(bmn\), while the directional arrangement remains fixed.

Equations (32) and (35) give

\[\fitmath{\begin{aligned}
\Phi(\widetilde Z_b)
&\ge F_b-wbmn\rho_L-2dL\log(1/f_b)\\
&\ge bn\,a(A,B)-wbmn\rho_L-o_L(b).
\end{aligned}}\]

Compare this inequality with (34), divide by \(b\), and let \(b=2^k\to\infty\). We obtain

\[\fitmath{\begin{aligned}
\Phi(X)+W(S)\bigl(\log(1/p)+2\varepsilon\bigr)
\ge n\,a(A,B)-wmn\rho_L.
\end{aligned}}\]

Now let \(L\to\infty\), so that \(\rho_L\to0\), and then let \(\varepsilon\downarrow0\). This proves (1).

The order of limits does not require uniformity of the box construction in the amplified target. The box limit in Lemma 3 is completed for each fixed finite target. The power limit in Corollary 4 is taken after that lemma has been established. Only then do we let \(b\to\infty\) for fixed \(L,\varepsilon,n,X\).

Finally, there are only finitely many linear subspaces between \(A\) and \(B\). Let \(K_*\) attain \(a(A,B)\). Since \(K_*\) is a union of \(A\)-cosets, \(T_{K_*}\in\mathcal Q(A,B)\). Hence

\[\fitmath{\Phi(T_{K_*}^{\otimes n})=n\,a(A,B),}\]

and its projection fraction is one. Together with (1), this proves (2).

\section{An exact lower bound for every ordinary system}

For exact code-space membership, there is a different proof that avoids probes, modular flat existence, and boundary flux. It also strengthens the quantifier over ordinary spectral systems.

\textbf{Theorem 8.} For every ordinary complex spectral system \(H\) on the entire Euclidean plane realizing Euclidean wire distance, every integer \(n\ge1\), and every nonzero \(T\in\mathcal Q(A,B)^{\otimes n}\),

\[\fitmath{\boxed{H(T)\ge n\,a(A,B).}}\]

We use two additional ordinary spectral properties from [1, 2].

First, the recession inequality of [2, Appendix A] states that for a fixed nonzero tensor \(D\) and two placement lists \(x,y\) of the same length,

\[\fitmath{H(D;x+y)\le H(D;x)
+\limsup_{a\to\infty}\frac{H(D;ay)}a.}\]

It follows from joint convexity and continuity in the placement variables: write \(x+y\) as the convex combination of \(ax/(a-1)\) and \(ay\) with respective weights \(1-1/a\) and \(1/a\), and take the limit. No general dilation homogeneity is needed.

Second, the common-label copying inequality of [1], also used in [2, Appendix A], states that if the same \(q\)-valued basis label is already readable at every site of a nonempty set \(P\), adding a copy at \(y_0\) increases the cost by at most

\[\fitmath{w\bigl(W(P\cup\{y_0\})-W(P)\bigr).}\]

The tensor may carry other registers. We will use this rule to localize information-set contributions to individual directional chambers.

\textbf{Proof.} Normalize \(T\) by a nonzero scalar. Write

\[\fitmath{D=|\operatorname{supp}T|,
\qquad h=\log D.}\]

The proof first produces a large subset of the support on which all the directional information sets are injective.

\subsection{A large simultaneously readable subset}

In the representation (27), let

\[\fitmath{F=\{u\in G:\psi_u\ne0\}.}\]

This time choose the uniform distribution on the logical support \(F\), not the squared amplitude distribution. We have \(D=|A|^n|F|\). Choosing a uniform logical word in \(F\) and then a uniform physical word in its coset gives the uniform distribution on \(\operatorname{supp}T\).

Apply Lemma 6 and the random coset construction (29) to this logical distribution. Let \(\widehat T_b\) be the transformed tensor power, with support \(\mathcal E_b\). Since the transform is a basis permutation, \(|\mathcal E_b|=D^b\), and the transformed uniform physical distribution is uniform on \(\mathcal E_b\).

In (31), we may thus use \(P_z=\operatorname{Unif}(\mathcal E_b)(z)\). Jensen's inequality gives

\[\fitmath{\begin{aligned}
\mathbb E|\mathcal E_b\cap\mathcal D_b|
&=D^b\,\mathbb E_{z\sim\operatorname{Unif}(\mathcal E_b)}r_z\\
&\ge D^b\,2^{-\sum_i e_i}\\
&=2^{bh-o(b)}.
\end{aligned}}\]

Fix a choice of the cosets for which the intersection \(\mathcal E'_b=\mathcal E_b\cap\mathcal D_b\) satisfies

\[\fitmath{\log|\mathcal E'_b|=bh-o(b).}\]

This set projects injectively onto every \(I_g^{(b)}\) constructed for the row reference codes. Surjectivity is no longer needed.

The size of each such information set is \(r_b=\sum_i\dim K_i\). By (23), (28), and the entropy chain rule,

\[\fitmath{\begin{aligned}
wr_b
&=bn\log|A|+\sum_i\log|M_i|\\
&=bn\log|A|+\sum_i h_i+o(b)\\
&=bh+o(b).
\end{aligned}}\]

We have therefore obtained

\[\fitmath{\log|\mathcal E'_b|=bh-o(b),
\qquad
wr_b=bh+o(b),}\tag{36}\]

while the flux \(F_b\) still satisfies (32).

\subsection{Copying to distant sites}

Take a centrally symmetric zonotope

\[\fitmath{Z=\sum_a[-v_a,v_a]}\]

generated in the normal directions of the fixed directional arrangement. If necessary, add two independent directions and refine the chambers so that \(Z\) has nonempty interior. Scale \(Z\) to ensure

\[\fitmath{h_Z(g)>\max_i|g\cdot x_i|
\qquad(g\in\mathbb S^1).}\]

Let \(\mathcal V\) be its vertex set. For a general direction, the exposed vertex is

\[\fitmath{\sum_a\operatorname{sgn}(g\cdot v_a)v_a.}\]

Distinct chambers have different sign patterns. In a direction belonging to one chamber, the sign pattern of another chamber is strictly suboptimal on at least one generating segment and cannot give the same exposed vertex. Conversely, the normal cone of each vertex contains a general direction. Thus each vertex \(v\) corresponds to an open chamber \(\Gamma_v\).

The zonotope, its vertices, and this refinement are independent of \(b\).

For a real number \(R\ge1\), copy every scalar letter \(j\) of \(\widehat T_b\) to all sites in

\[\fitmath{x_j+R\mathcal V.}\]

Call the resulting tensor \(Q_{b,R}\). We claim

\[\fitmath{H(Q_{b,R})\le bH(T)+RW(Z)bh.}\tag{37}\]

To prove this, view \(Q_{b,R}\) as a coefficient array indexed by pairs \((j,v)\), with each original word recorded once at every vertex index and its original coefficient preserved. Decompose the placement list into the lists \((x_j)_{j,v}\) and \((Rv)_{j,v}\).

For the first placement, copies of a basis label can be added and removed locally, so the cost is \(bH(T)\). For the placement \((aRv)_{j,v}\), each vertex has a register for the entire support word. Relabeling the occurring basis words and removing the nonzero coefficients at one vertex turns this tensor into a common diagonal of size \(D^b\), by local transformations reversible on the relevant support. Its cost is exactly \(aRW(Z)bh\).

The recession inequality proves (37).

Since \(h_Z(g)>\max_i|g\cdot x_i|\) and \(R\ge1\), the origin belongs to \(x_j+RZ\) for every \(j\). Adding the origin to \(x_j+R\mathcal V\) does not increase its width. The copying inequality therefore allows us to place another copy of each scalar letter at the origin for free.

The origin now holds the complete word. A local linear map there can delete all terms outside \(\mathcal E'_b\) and change every remaining nonzero amplitude to one.

For each \(v\in\mathcal V\), let \(I_v\) be the information set assigned to the chamber \(\Gamma_v\). For every \(j\in I_v\), copy the letter \(j\) to \((R+1)v\). At each application of the copying rule, mark the original copies at \(x_j+R\mathcal V\); copies previously added for other vertices may be retained as additional registers.

The cost increment per bit for this operation is at most

\[\fitmath{\begin{aligned}
D_{v,R}(x_j)
={}&W\bigl((x_j+R\mathcal V)\cup\{(R+1)v\}\bigr)\\
&-RW(Z).
\end{aligned}}\]

Each new vertex now has enough information to identify the full word in \(\mathcal E'_b\). By injectivity, its occurring input basis words can be mapped to the corresponding complete-word labels, and this map can be extended linearly to the remaining basis vectors. Apply linear functionals sending every basis label to one on unused registers.

The resulting tensor is the common diagonal of size \(|\mathcal E'_b|\) at the sites \((R+1)\mathcal V\). Monotonicity and (37) yield

\[\fitmath{\begin{aligned}
(R+1)W(Z)\log|\mathcal E'_b|
\le{}& bH(T)+RW(Z)bh\\
&+w\sum_v\sum_{j\in I_v}D_{v,R}(x_j).
\end{aligned}}\tag{38}\]

\subsection{Localizing the copying cost}

The support-function expression for width gives

\[\fitmath{\begin{aligned}
D_{v,R}(x)=\int
\bigl[
R(g\cdot v-h_Z(g))+g\cdot(v-x)
\bigr]_+\,d\sigma(g).
\end{aligned}}\]

In the chamber \(\Gamma_v\), the coefficient of \(R\) is zero. In every other open chamber, that coefficient is strictly negative. The positive part is bounded by \(\|v-x\|\). Dominated convergence, together with the choice of the scale of \(Z\), therefore gives

\[\fitmath{D_{v,R}(x)\longrightarrow
\int_{\Gamma_v}(h_Z(g)-g\cdot x)\,d\sigma(g).}\]

There are only finitely many pairs of actual positions \(x\) and vertices \(v\). The convergence error is therefore at most a common \(\eta_R\to0\).

Each chamber has \(r_b\) selected coordinates. Summing the limiting expressions and using the definition of \(F_b\), we obtain

\[\fitmath{w\sum_v\sum_{j\in I_v}D_{v,R}(x_j)
=wr_bW(Z)-F_b+O(b\eta_R),}\]

where the constant depends only on the fixed \(m,n,q,Z\).

Substituting into (38) and rearranging gives

\[\fitmath{\begin{aligned}
bH(T)\ge{}& F_b-O(b\eta_R)\\
&+W(Z)\bigl[
(R+1)\log|\mathcal E'_b|-Rbh-wr_b
\bigr].
\end{aligned}}\]

For each fixed \(R\), the bracketed term is \(o_R(b)\) by (36). Divide by \(b\), use \(F_b\ge bn\,a(A,B)\), and let \(b=2^k\to\infty\). This yields

\[\fitmath{H(T)\ge n\,a(A,B)-O(\eta_R).}\]

Letting \(R\to\infty\) proves Theorem 8.

This argument shows that the exact-space lower bound does not depend on choosing a different maximizing spectral system for each tensor. Its support deletion and coefficient inversion at the origin, however, are exact operations with no control on their operator norms. They do not directly provide the stability needed for the projection bound.

\section{Maximum distance separable encodings}

We now specialize to the MDS setting and eliminate the spectral optimization from the single-copy benchmark.

Fix integers

\[\fitmath{t\ge2,\qquad
\ell\ge3\text{ odd},\qquad
m=2t+\ell,}\]

and let \(q\ge m+\ell\) be prime. Let

\[\fitmath{C\le\mathbb F_q^\ell\times\mathbb F_q^m}\]

be a linear \([m+\ell,t+\ell]\) MDS code, meaning that its projection onto any \(t+\ell\) coordinates is a bijection.

Place the first \(\ell\) logical legs at one internal contraction point, and the remaining \(m\) physical legs at the vertices \(x_1,\ldots,x_m\) of a strictly convex planar polygon. Define

\[\fitmath{\begin{aligned}
B&=\{b:\text{there exists }u\text{ with }(u,b)\in C\},\\
A&=\{b:(0,b)\in C\}.
\end{aligned}}\]

\subsection{Identifying the quantum code space}

Since \(m\ge t+\ell\), projection onto the physical coordinates is injective on \(C\). Every \(b\in B\) therefore determines a unique logical word. Let

\[\fitmath{\lambda_0:B\longrightarrow\mathbb F_q^\ell}\]

be the resulting linear map. It is surjective and has kernel \(A\).

The code \(B\) is an \([m,t+\ell]\) MDS code. The code \(A\) is an \([m,t]\) MDS code: fixing the \(\ell\) logical symbols to zero and specifying any \(t\) physical symbols uniquely determines the original codeword.

Each logical word has exactly \(q^t\) physical words in its fiber. The encoding

\[\fitmath{V|u\rangle=q^{-t/2}T_{\lambda_0^{-1}(u)}}\]

therefore has normalized, mutually orthogonal columns. In particular,

\[\fitmath{V^\dagger V=I,
\qquad
VV^\dagger=\Pi_{A,B}.}\tag{39}\]

Contracting all \(n\ell\) logical legs at the common internal site permits arbitrary joint logical amplitudes. The resulting physical tensors range over precisely \(\mathcal Q(A,B)^{\otimes n}\), and the internal site carries no nontrivial output factor after contraction.

For \(M\le\mathbb F_q^\ell\), put \(D_M=\lambda_0^{-1}(M)\). Every subspace \(A\le K\le B\) is uniquely \(D_M\) for \(M=\lambda_0(K)\). Hence

\[\fitmath{h_*=\min_{M\le\mathbb F_q^\ell}\Phi(T_{D_M})=a(A,B).}\]

We obtain the following consequence of Theorems 1 and 8.

\textbf{Corollary 9.} For every integer \(n\ge1\) and nonzero \(X\in(\mathbb C^E)^{\otimes n}\), let

\[\fitmath{p_n=\frac{\|(VV^\dagger)^{\otimes n}X\|_F^2}
{\|X\|_F^2}.}\]

If \(p_n>0\), then

\[\fitmath{\boxed{
\mathcal P_2(X)+W(S)\log(1/p_n)\ge nh_*.
}}\tag{40}\]

The minimum cost of a nonzero tensor in \(\operatorname{im}V^{\otimes n}\) is \(nh_*\). Every ordinary spectral system on the whole plane satisfies the same lower bound on that image.

\subsection{The finite formula}

For \(I\subseteq[m]\), let

\[\fitmath{E_I=\{z\in\mathbb F_q^m:z_j=0\text{ for }j\notin I\},}\]

and define the logical subspace

\[\fitmath{L_I=\lambda_0(B\cap E_I)\le\mathbb F_q^\ell.}\]

Number the physical coordinates and polygon vertices in the same cyclic order, with \(x_{m+1}=x_1\), and write \(d_{ij}=\|x_i-x_j\|\).

For \(1\le i<j\le m\), define the interval \(I_{ij}=\{i+1,\ldots,j\}\) and the weight

\[\fitmath{\lambda_{ij}
=\frac{
d_{i,j}+d_{i+1,j+1}-d_{i,j+1}-d_{i+1,j}
}{2}.}\tag{41}\]

\textbf{Proposition 10.} The weights \(\lambda_{ij}\) are nonnegative and sum to \(W(S)\), which equals half the polygon's perimeter. The single-copy minimum is given by

\[\fitmath{\boxed{
\begin{aligned}
\frac{h_*}{\log q}
&=\min_{M\le\mathbb F_q^\ell}
\sum_{1\le i<j\le m}\lambda_{ij}c_{I_{ij}}(M),\\
c_{I_{ij}}(M)
&=\min\{t,j-i,m-j+i\}+\dim M\\
&\quad-\dim(M\cap L_{I_{ij}})\\
&\quad-\dim(M\cap L_{I_{ij}^c}).
\end{aligned}
}}\tag{42}\]

\textbf{Proof.} We compute the finite-field contribution and the geometric weight of each cut separately.

\subsection{Finite-field contributions}

The shortening dimensions of the two MDS codes are

\[\fitmath{\begin{aligned}
\dim(B\cap E_I)&=(|I|-t)_+,\\
\dim(A\cap E_I)&=(|I|-t-\ell)_+.
\end{aligned}}\]

For example,

\[\fitmath{\begin{aligned}
\dim(B\cap E_I)
&=\dim B-\dim\pi_{I^c}B\\
&=t+\ell-\min(t+\ell,m-|I|).
\end{aligned}}\]

The formula for \(A\) follows in the same way from its dimension \(t\).

Restricting \(\lambda_0\) to \(B\cap E_I\) gives

\[\fitmath{\begin{aligned}
\dim L_I
&=(|I|-t)_+-(|I|-t-\ell)_+,\\
\dim L_I+\dim L_{I^c}&=\ell.
\end{aligned}}\tag{43}\]

The last equality is only a dimension identity. It does not establish that the two subspaces are complementary.

Let \(M\le\mathbb F_q^\ell\) have dimension \(\mu\). Then \(\dim D_M=t+\mu\). The image and kernel of \(\lambda_0\) restricted to \(D_M\cap E_I\) are \(M\cap L_I\) and \(A\cap E_I\), respectively. It follows that

\[\fitmath{\dim(D_M\cap E_I)
=(|I|-t-\ell)_++\dim(M\cap L_I).}\]

Using (5), write \(\log r_{T_{D_M}}(I)=w\,c_I(M)\). The rank exponent is

\[\fitmath{\begin{aligned}
c_I(M)
&=\dim D_M-\dim(D_M\cap E_I)\\
&\qquad-\dim(D_M\cap E_{I^c})\\
&=\min\{t,|I|,m-|I|\}+\mu\\
&\qquad-\dim(M\cap L_I)-\dim(M\cap L_{I^c}).
\end{aligned}}\tag{44}\]

In the last equality we used

\[\fitmath{\begin{aligned}
&t-(|I|-t-\ell)_+-(|I^c|-t-\ell)_+\\
&\qquad=\min\{t,|I|,m-|I|\}.
\end{aligned}}\]

If \(|I|\le t\), then \(L_I=0\) and \(L_{I^c}=\mathbb F_q^\ell\), so the three terms involving \(M\) cancel. The same conclusion holds when \(|I^c|\le t\). Thus all cuts with smaller side of size at most \(t\) have the same rank exponent for every logical subspace. Differences between candidate prices arise only from cuts with both sides larger than \(t\).

\subsection{Geometric weights of polygon cuts}

A general line cutting a strictly convex polygon selects a cyclic interval of vertices. Apart from trivial cuts, the two gaps where the selected side changes uniquely identify the unoriented cut.

Define the unoriented cut weight from (5) by

\[\fitmath{\begin{aligned}
\gamma_{ij}
=\frac12\int\int_{\mathbb R}
\mathbf 1_{\{I_x(g,s)\in\{I_{ij},I_{ij}^c\}\}}
\,ds\,d\sigma(g).
\end{aligned}}\]

For two vertices \(x_a,x_b\), the interval of thresholds separating them in direction \(g\) has length \(|g\cdot(x_a-x_b)|\). The normalization of \(\sigma\) gives

\[\fitmath{\frac12\int|g\cdot(x_a-x_b)|\,d\sigma(g)=d_{ab}.}\]

It follows that

\[\fitmath{d_{ab}=\sum_{i<j}\gamma_{ij}
\left|\mathbf 1_{\{a\in I_{ij}\}}
-\mathbf 1_{\{b\in I_{ij}\}}\right|.}\tag{45}\]

Consider a single cyclic interval cut, and let \(\epsilon_a\in\{0,1\}\) specify the side containing vertex \(a\). In the distance combination

\[\fitmath{d_{i,j}+d_{i+1,j+1}-d_{i,j+1}-d_{i+1,j},}\]

the coefficient of this cut is

\[\fitmath{2(\epsilon_i-\epsilon_{i+1})(\epsilon_{j+1}-\epsilon_j).}\]

A nontrivial interval has exactly two changes of side. The coefficient is therefore two when its gaps are \(i,j\) and zero otherwise. Substitution into (45) proves \(\gamma_{ij}=\lambda_{ij}\).

The integral definition proves nonnegativity. Almost every nontrivial threshold cut contributes to exactly one unoriented interval. Consequently,

\[\fitmath{\begin{aligned}
\sum_{i<j}\lambda_{ij}
&=\frac12\int
\left(\max_a g\cdot x_a-\min_a g\cdot x_a\right)
\,d\sigma(g)\\
&=W(S).
\end{aligned}}\]

Alternatively, summing (45) over adjacent vertex pairs counts every nontrivial interval twice, since it separates the endpoints of exactly two polygon edges. Therefore

\[\fitmath{\lambda_{ij}\ge0,
\qquad
\sum_{i<j}\lambda_{ij}
=W(S)=\frac12\operatorname{per}(\operatorname{conv}S).}\tag{46}\]

Finally, substituting (44) and the interval weights into the subgroup cut formula (5) gives (42). This proves Proposition 10.

\subsection{Exact computation and attainment}

Define

\[\fitmath{h_0=w\sum_{i<j}\lambda_{ij}
\min\{t,j-i,m-j+i\}.}\]

Equivalently, Proposition 10 gives

\[\fitmath{\begin{aligned}
h_*=h_0-w\max_{M\le\mathbb F_q^\ell}
\Bigl\{
&\sum_{i<j}\lambda_{ij}
\bigl[\dim(M\cap L_{I_{ij}})\\
&\qquad+\dim(M\cap L_{I_{ij}^c})\bigr]\\
&-W(S)\dim M
\Bigr\}.
\end{aligned}}\tag{47}\]

This expression requires only finite-field computations and finitely many geometric distances.

Starting from a generator matrix of \(C\), one obtains \(B\) and \(\lambda_0\) by linear algebra. For each cyclic interval and its complement, solve the equations requiring the physical coordinates outside that set to vanish, and take the logical image to obtain \(L_I\). Compute the weights using (41). Finally, enumerate the subspaces \(M\) by their unique reduced row-echelon bases and compute their intersection dimensions.

The same \(M\) must be used in every summand before optimizing. Taking separate minima for different cuts would not compute the benchmark in (42).

This procedure is finite, but no polynomial running-time bound in \(\ell\) is asserted. For real algebraic vertex coordinates, the distances and all candidate values after removing the common factor \(\log q\) are real algebraic numbers and can be compared exactly. For arbitrary real coordinates, (42) is an expression involving finitely many real distances and comparisons, without an assumption of a finite representation for arbitrary real numbers.

If \(M_*\) attains the minimum, then

\[\fitmath{V\left(
|M_*|^{-1/2}\sum_{u\in M_*}|u\rangle
\right)
=|D_{M_*}|^{-1/2}T_{D_{M_*}}.}\]

Thus, for every \(n\), the tensor

\[\fitmath{X_n=T_{D_{M_*}}^{\otimes n}}\]

satisfies

\[\fitmath{p_n=1,
\qquad
\mathcal P_2(X_n)=nh_*.}\]

The same single-copy linear logical state attains the optimum at every copy count.

\section{Endpoint codes and sharpness}

\subsection{When the endpoint codes are optimal}

Equations (43) and (44) imply

\[\fitmath{\Phi(T_A)=\Phi(T_B)=h_0.}\]

Suppose that for every positively weighted interval cut,

\[\fitmath{L_I\cap L_{I^c}=0.}\]

By (43), the two subspaces are then complementary. For any \(M\),

\[\fitmath{\dim(M\cap L_I)+\dim(M\cap L_{I^c})\le\dim M.}\]

Equation (47) gives \(h_*=h_0\).

More generally, the necessary and sufficient condition for endpoint optimality is that every \(M\le\mathbb F_q^\ell\) satisfy

\[\fitmath{\begin{aligned}
\sum_{i<j}\lambda_{ij}
\bigl[
&\dim(M\cap L_{I_{ij}})\\
&+\dim(M\cap L_{I_{ij}^c})
\bigr]\le W(S)\dim M.
\end{aligned}}\tag{48}\]

Indeed, the expression maximized in (47) is zero at both \(M=0\) and \(M=\mathbb F_q^\ell\). Its maximum is zero precisely when (48) holds for every \(M\).

Complementarity on every positively weighted cut is sufficient, but the MDS property alone does not guarantee it.

\subsection{An intermediate logical subspace can be strictly better}

Consider

\[\fitmath{t=2,\qquad \ell=3,\qquad m=7,\qquad q=13.}\]

Over \(\mathbb F_{13}\), take the evaluation code of polynomials of degree less than five at ten distinct points. Use the three roots of \(z^3=12\) as logical evaluation points, the three roots of \(z^3=1\) as the first physical group \(I\), and the three roots of \(z^3=8\) together with zero as the second physical group \(I^c\).

Explicitly, the three root sets are

\[\fitmath{\{12,10,4\},\qquad
\{1,3,9\},\qquad
\{2,6,5\}.}\]

The elements \(1,3,9\) are the distinct cube roots of unity. Multiplication of this set by \(-1\) and \(2\) gives the other two root sets. Their cube values are distinct, so the ten evaluation points, including zero, are all different.

Any five evaluations determine a polynomial of degree less than five. This is therefore a linear \([10,5]\) MDS code. Number the physical evaluation points in the displayed order, with zero last.

Consider the polynomials

\[\fitmath{f(z)=z(z^3-8),
\qquad
g(z)=z(z^3-1).}\]

The polynomial \(f\) vanishes on \(I^c\), and \(g\) vanishes on \(I\). On the logical evaluation points, their values are \(4z\) and \(11z\), respectively.

Let \(U\) be the logical line spanned by the evaluation vector \((z)_{z^3=12}\). It follows that

\[\fitmath{U\subseteq L_I\cap L_{I^c}.}\]

By (43), \(\dim L_I=1\) and \(\dim L_{I^c}=2\), so \(U=L_I\). Formula (44) gives

\[\fitmath{c_I(0)=c_I(\mathbb F_{13}^3)=2,
\qquad
c_I(U)=2+1-1-1=1.}\]

We choose a placement that gives this cut most of the geometric weight.

Place the seven physical sites on the unit circle at the following cyclic angles, with \(\eta=1/100\):

\[\fitmath{-\eta,\quad 0,\quad \eta,\quad
\pi-\eta,\quad\pi-\eta/3,\quad
\pi+\eta/3,\quad\pi+\eta.}\]

These are the vertices of a strictly convex heptagon. The main cut \(I\mid I^c\) is represented by \(I_{3,7}=I^c\). The distances satisfy

\[\fitmath{d_{3,7}=d_{4,1}=2,
\qquad
d_{3,1}=d_{4,7}=2\sin\eta.}\]

Its weight from (41) is therefore

\[\fitmath{\lambda=2-2\sin\eta.}\]

The half-perimeter, computed by the unit-circle chord formula, is

\[\fitmath{\begin{aligned}
W(S)
&=2\sin(\eta/2)+3\sin(\eta/3)+2\cos\eta\\
&\le2+2\eta.
\end{aligned}}\]

By (46), all other cuts together have weight at most

\[\fitmath{2\eta+2\sin\eta\le4\eta.}\]

The rank exponent of any cut of a seven-party \(q\)-ary tensor is at most the size of the smaller side, hence at most three. We conclude that

\[\fitmath{\frac{\Phi(T_{D_U})}{\log 13}\le\lambda+12\eta,
\qquad
\frac{h_0}{\log 13}\ge2\lambda.}\]

Since

\[\fitmath{\lambda-12\eta\ge2-14\eta=1.86>0,}\]

we have

\[\fitmath{h_*\le\Phi(T_{D_U})<h_0.}\]

This example disproves endpoint optimality, not the projection bound.

We can also determine the minimizing logical subspaces exactly. Let \(M'=L_{I^c}\). A polynomial of degree at most four vanishing on \(I\) is of the form

\[\fitmath{(z^3-1)(a+bz).}\]

Its logical evaluation vector belongs to the plane spanned by the evaluations of \(1,z\), which is therefore \(M'\). Since \(L_I=U\subset M'\), equation (44) becomes

\[\fitmath{c_I(M)
=2+\dim M-\dim(M\cap M')
-\mathbf 1_{\{U\le M\}}.}\]

This exponent equals one exactly when \(U\le M\le M'\), namely for \(M=U\) or \(M=M'\). Every other \(M\) contributes at least \(2\lambda\log 13\) on the main cut alone, strictly more than the entire price of \(T_{D_U}\).

It remains to compare the two candidates. Let \(\operatorname{ev}\) denote evaluation at the seven physical points. On the logical points \(z^3=-1\), and hence

\[\fitmath{\begin{aligned}
D_U&=\operatorname{ev}\langle z,z^3+1,z^4\rangle,\\
D_{M'}&=\operatorname{ev}\langle1,z,z^3,z^4\rangle.
\end{aligned}}\]

For the finite-field diagonal matrix

\[\fitmath{J_0=\operatorname{diag}(3,3,3,1,1,1,7),}\]

we have

\[\fitmath{D_{M'}=(J_0D_U)^\perp.}\]

To verify the relation, consider products of the displayed generating polynomials. Positive-degree monomials whose degrees are not multiples of three have zero sum on each three-element root set, and vanish at zero. The remaining weighted sums to check are those of \(z^3+1\) and \(z^3(z^3+1)\). They are, respectively,

\[\fitmath{18+27+7=52,
\qquad
18+216=234,}\]

both zero in \(\mathbb F_{13}\). This proves orthogonality, and the two code dimensions sum to \(3+4=7\).

For any linear code \(K\),

\[\fitmath{\dim(K^\perp\cap E_J)=|J|-\dim\pi_JK.}\]

Substitution in the subgroup cut rank formula shows that \(K\) and \(K^\perp\) have identical cut ranks. Nonzero coordinate scalings also preserve those ranks. Hence the two candidates have the same price, and

\[\fitmath{\boxed{
h_*=\Phi(T_{D_U})=\Phi(T_{D_{M'}})<h_0.
}}\]

Thus optimizing over all intermediate logical subspaces cannot in general be replaced by checking the fixed logical basis state and the fully uniform logical state.

\subsection{The projection coefficient is uniformly sharp}

Take the single-copy physical basis tensor

\[\fitmath{X=|0,\ldots,0\rangle.}\]

It is a nonzero simple tensor, so its price is zero. By the normalized coset projection formula,

\[\fitmath{\Pi_{A,B}X=q^{-t}T_A,
\qquad
\|T_A\|_F^2=q^t.}\]

Its projection fraction is therefore \(p_1=q^{-t}\), and (40) requires

\[\fitmath{tW(S)\log q\ge h_*.}\]

Fix the code and parameters. Place \(t\) vertices on an increasingly short arc of the unit circle and the other \(m-t\) vertices on an increasingly short arc centered at the antipodal point. At every finite stage choose distinct vertices, preserving strict convexity.

By the distance formula (41), the weight \(\lambda_{\mathrm{main}}\) of the cut separating the two clusters tends to two. The half-perimeter tends to two as well, so the sum of all other weights tends to zero.

The smaller side of the main cut has size \(t\). By (44), its exponent is \(t\) for every logical subspace \(M\). All other rank exponents are nonnegative. Since \(h_*\le h_0\), we have

\[\fitmath{t\lambda_{\mathrm{main}}\log q
\le h_*\le h_0\le tW(S)\log q.}\]

As \(\lambda_{\mathrm{main}}/W(S)\to1\), it follows that

\[\fitmath{\frac{h_*}{tW(S)\log q}\longrightarrow1.}\]

Consequently, there is no constant \(c<1\) for which replacing \(W(S)\) by \(cW(S)\) in (40) is valid uniformly over the stated placements.

\section{Boundary cases and limitations}

The projection theorem makes no finite lower-bound assertion when \(p=0\). Its proof normalizes by the projected norm only when that norm is positive. At \(p=1\), orthogonality of the projector is equivalent to exact membership in the entire code space, including arbitrary joint amplitudes across logical legs and copies.

The polarization construction permits \(M_i=0\) and \(M_i=G\). These choices respectively prescribe one logical letter after the prefix or allow every logical letter in the target row. They do not assert that the finite-block conditional source distribution is already deterministic or uniform. The required statement is the aggregate entropy estimate (23).

The boundary comparison allows coincident ports, empty information sets, and full information sets. A decomposition with only one nonzero summand requires no position selector. For several nonzero summands, even zero individual prices do not justify dropping the selector cost.

The prime-field assumption enters through the identification of additive subgroups with \(\mathbb F_q\)-linear subspaces in Lemma 6. For a general prime power, the additive subgroup produced by this argument need not be linear over the full field.

Finally, neither the MDS assumption nor the parity of \(\ell\) enters Theorem 1. The additional MDS hypotheses give the encoding identification and shortening formulas, while strict convexity gives the closed interval weights. The projection inequality itself holds for every pair of nested linear codes over a prime field and every planar placement, under the stated spectral inputs.
\section*{Use of generative AI}
Zibo Diao organized the automated investigation. OpenAI Codex developed the mathematical arguments and prepared the manuscript. Google Gemini and Anthropic Claude reviewed the underlying draft. Codex assessed their comments. The proofs await independent human verification.
\clearpage
\section*{References}

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[1]}OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}. November 24, 2026.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[2]}OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}. December 11, 2026.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[3]}Z. Wang. \emph{Coherent sums of pairwise resources for half-rate linear MDS tensors}. \href{https://hexagonmath.org/2612.04691v1}{Hexagon 2612.04691v1}. Lemma 3 in Section 3 and Section 4.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[4]}X. Zhan. \emph{Sharp link-dimension thresholds for coherent routing of quantum erasure codes}. \href{https://hexagonmath.org/2612.02102v2}{Hexagon 2612.02102v2}. Lemma 2.1 and Appendix A.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[5]}W. Bergamo. \emph{Code tensors after contraction: Arithmetic circuits and low-rank terms across many cuts}. \href{https://hexagonmath.org/2612.08487v1}{Hexagon 2612.08487v1}, marked Version 2. Section 2.2 and Proposition 2.1.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[6]}E. Ar{\i}kan. \emph{Source Polarization}. ISIT, 2010, pp. 899--903. \href{https://doi.org/10.1109/ISIT.2010.5513567}{doi:10.1109/ISIT.2010.5513567}.

\noindent\hangindent=1.6em\hangafter=1\makebox[1.6em][l]{[7]}A. G. Sahebi and S. S. Pradhan. \emph{Multilevel Channel Polarization for Arbitrary Discrete Memoryless Channels}. IEEE Transactions on Information Theory, 2013, pp. 7839--7857. \href{https://doi.org/10.1109/TIT.2013.2282611}{doi:10.1109/TIT.2013.2282611}.
\end{document}